\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl,accsupp}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\g}{\mathfrak g}
\newcommand{\eps}{\varepsilon}
\newcommand{\GH}{d_{\mathrm{GH}}}
\newcommand{\J}{\mathcal J}
\newcommand{\LL}{\mathcal L}

\newcommand{\mathcopy}[1]{\copyeq{#1}{#1}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\relax\fi
\setlist{itemsep=2pt,topsep=4pt}
\title{Sharp Convergence Rates for Nilpotent Word Balls\\
and Their Asymptotic Cones}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{pdfcreator={},pdfproducer={},pdftitle={Sharp Convergence Rates for Nilpotent Word Balls and Their Asymptotic Cones},pdfauthor={Akihiro Koide}}
\begin{document}
\maketitle

\begin{abstract}
For finitely generated nilpotent groups of class $s$, the best universal
power of convergence of rescaled word balls to their asymptotic cones
in Gromov--Hausdorff distance is $1/s$. We prove sharpness of the
known upper bound by a fixed four-generator example in every class
$s\ge3$. This disproves the square-root conjecture of Breuillard and
Le Donne. The lower bound holds for arbitrary correspondences.
Distances to finitely many points determine horizontal coordinates to
within the distortion, and a second rescaling detects a central
displacement invisible in the graded bracket.
In the subclass with Carnot completion, the square-root rate holds
through class four. On a free nilpotent group of rank three and
class $s\ge5$, one additional generator gives a lower bound of order
$\mathcopy{n^{-1/2+1/(24s)}}$. Here the obstruction comes from two different
area increments above the same horizontal direction.
For comparison at fixed points, we obtain a separate sequence of
exponents. The sharp additive powers in classes five and seven are
$5/9$ and $3/5$, respectively.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}

Let $\Gamma$ be a finitely generated nilpotent group, $S$ a finite
symmetric generating set and $\rho$ its word metric. Write
$|g|_S=\rho(1,g)$. Pansu's limit theorem \cite{Pansu} identifies the
asymptotic cone with a graded group $G_\infty$. Its horizontal unit
ball is the convex hull of the images of $S$ in the real
abelianization. Write $d$ for the associated sub-Finsler metric and put
\begin{equation}\label{eq:balls}
 \mathcopy{A_n=(B_\rho(1,n),\rho/n),\qquad D=(B_d(1,1),d),\qquad
 L_n(\Gamma,S)=\GH(A_n,D).}
\end{equation}
Balls are closed and carry the restrictions of the ambient metrics.
In particular, the distance used in $A_n$ may be realized by a word
whose path leaves the ball. We use the unpointed Gromov--Hausdorff
distance, half the infimum of the distortions of correspondences.
A correspondence projects onto both spaces, and its distortion is
the supremum of the absolute differences between corresponding
distances. The scales $n$ are positive integers.

\begin{theorem}[Sharp universal exponent]\label{th:main}
For each $s\ge1$, every group of nilpotency class at most $s$ satisfies
\begin{equation}\label{eq:upper}
 \mathcopy{L_n(\Gamma,S)\le C_{\Gamma,S}\,n^{-1/s}.}
\end{equation}
For each $s$ there is a fixed torsion-free group $\Gamma_s$ of class
$s$ and a fixed generating set $S_s$ for which
\begin{equation}\label{eq:sharp}
 \mathcopy{L_n(\Gamma_s,S_s)\ge c_s\,n^{-1/s}\qquad(n\ge1).}
\end{equation}
For $s\ge3$ one can take four generators and their inverses.
\end{theorem}

We use the numbering of the arXiv versions cited below.
Breuillard and Le Donne \cite[Theorem 2.2]{BLD} obtained the powers $1$, $1/2$
and $2/(3s)$ in classes one, two and $s>2$, respectively. They
proved sharpness in class two and conjectured in the introduction
that $1/2$ would work independently of the class. For the known
upper bound $1/s$, Gianella \cite[Proposition 45]{Gianella} controls
the passage from the word metric to the Stoll metric. Combine this
with the comparison to the graded metric in
\cite[Proposition 21]{Gianella}. See also Tashiro \cite[p.~2]{Tashiro}. We give a proof with uniform control of the
coordinates needed below. The new assertion in Theorem~\ref{th:main}
is the matching lower bound for every $s\ge3$. Thus even if the
constant can depend on the marked group, no positive power works
in all classes. Here and below, sharpness refers to a worst case
among the indicated groups and generating sets.

The first example is particularly short. In class three, a
rectangle with sides of length $m$ in two commuting directions of
the cone closes in the original group with an error of weight three
and size $m^2$. Taking $m$ proportional to $n$ gives a distance of
order $\mathcopy{n^{-1/3}}$ after scaling. A correspondence may move all four
corners. The point of the proof is to show that it cannot move them
in a way that accounts for this error. We use the central products
studied by Llosa Isenrich, Pallier and Tessera \cite{LIPT}. Their
Theorem~C concerns sublinear bilipschitz equivalence with a fixed
multiplicative distortion. Here the multiplicative constant is one,
and the correspondence can be chosen independently on each ball.

\subsection{An obstruction on free nilpotent groups}

A different obstruction persists when the real group already equals
its associated graded group. Let $G$ be the free nilpotent Lie group
of class $s$ on $Y,X_1,X_2$, with its usual grading, and set
\[
 \mathcopy{Z=[X_1,X_2],\qquad
 S_0=\{\exp(\pm Y),\exp(\pm X_1),\exp(\pm X_2)\},\qquad
 \Gamma=\langle S_0\rangle .}
\]
Thus $\Gamma$ is the free nilpotent group of rank three and class
$s$. Fix $B=(s!)^2$. We prove in Section~\ref{sec:free} that
$\exp(Y+BZ)\in\Gamma$. Put
\begin{equation}\label{eq:two}
 \mathcopy{S=S_0\cup\{\exp(\pm(Y+BZ))\}.}
\end{equation}
The two positive letters over $Y$ have the same cost and distinct
increments of the $X_1X_2$ coordinate. They give the same horizontal
unit ball as $S_0$.

\begin{theorem}[Free nilpotent groups]\label{th:free}
For every $s\ge5$ the marking \eqref{eq:two} satisfies the
following bound with a positive constant depending only on the class.
\begin{equation}\label{eq:free}
 \mathcopy{L_n(\Gamma,S)\ge c_s\,n^{-1/2+1/(24s)}\qquad(n\ge1).}
\end{equation}
\end{theorem}

For instance $s=5$ gives $\mathcopy{L_n(\Gamma,S)\ge c_5 n^{-59/120}}$.
The optimal exponent for this marking remains open. The construction
also works in every fixed rank at least three, as explained at the
end of Section~\ref{sec:cost}. In contrast,
the square-root upper bound holds for every marking of every group
of class at most four whose completion admits a Carnot grading
(Corollary~\ref{cor:graded}).

The proof starts with a word whose \emph{image} ends near a prescribed
straight line. Changing the letters above $Y$ produces an area
variation. We use a bounded number of extra insertions to make
the first variation of the relative endpoint as small as the
quadratic error. An iterated integral of the squared area, first
available in degree five, then detects the change. Positivity forces this measurement
to be sharp on short intervals as well. On such an interval the
cost of creating the required area by horizontal motion alone
exceeds the available length. We use two successive partitions to
obtain a power bound even when the letters of the initial word
oscillate at arbitrary scales.

\subsection{Comparison at a prescribed point}

There is a second question about a single group. Given two
left-invariant sub-Finsler distances whose defining unit balls project
to the same set in the abelianization, how large can their difference
at the \emph{same} point be? In the discussion after Proposition~4.1
of \cite{BLD}, Breuillard and Le Donne propose a
square-root bound in their Proposition~3.1 and report having verified
it through class four for continuous metrics. Our comparison includes
word metrics and mixed pairs. The continuous examples in class five
already rule out such a bound in general.

A continuous metric here is the length metric of a norm on
a bracket-generating subspace of the Lie algebra, translated on the
left. The horizontal projection of its unit ball means the projection
of that norm ball. For a word metric we use the convex hull of the
projected generators.

For $s\ge2$ let $E_s$ be the maximum of
\begin{equation}\label{eq:chain}
 \mathcopy{2+\sum_{i=0}^{l-1}\frac{q_{i+1}-2q_i}{q_{i+1}-1},
 \qquad q_0=2,\quad q_{i+1}>2q_i,\quad q_l\le s ,}
\end{equation}
over integer chains, including $l=0$. Let $E_s^\circ$ denote the
maximum with all $q_i$ for $i\ge1$ odd.

\begin{theorem}[Fixed-point comparison]\label{th:fixed}
Let $d_1,d_2$ be as above in a simply connected nilpotent Lie group
of class at most $s$, with the same horizontal projection. A word
metric is on a uniform lattice, the same lattice if both are word
metrics. At points of the common domain,
\begin{equation}\label{eq:comparison}
 \mathcopy{\sup_{d_1(1,g)\le n}|d_1(1,g)-d_2(1,g)|
 \le C\, n^{\,1-1/E_s}\qquad(n\ge1).}
\end{equation}
On the free group above, there are two continuous metrics, and
also two word metrics on the same lattice, with
\begin{equation}\label{eq:fixedlow}
 \mathcopy{d_1(1,\exp(nY))=n,\qquad
 d_2(1,\exp(nY))\ge n+c\,n^{\,1-1/E_s^\circ}}
\end{equation}
for all sufficiently large integers $n$.
\end{theorem}

In particular the sharp additive exponents are $1/2$ for $2\le s\le4$,
$5/9$ for $s=5$ and $3/5$ for $s=7$. For $s=6$ the two bounds give
$5/9$ and $7/12$, leaving a gap. Let $\gamma_s$ be the supremum of the powers $\gamma$ for which
the bound $O(n^{1-\gamma})$ in \eqref{eq:comparison} holds for
every pair in Theorem~\ref{th:fixed}, with a constant depending on
the pair. Then
\begin{equation}\label{eq:asymp}
 \mathcopy{\frac1{\gamma_s}=\frac{2}{R_*}\log s+O(1),\qquad
 R_*>2,\qquad R_*=2(1+\log R_*).}
\end{equation}
Both the continuous pair and the discrete pair in \eqref{eq:fixedlow}
consist of metrics isometric by a
change of generators. This explains the need to keep \emph{both}
letters in \eqref{eq:two}. Large errors for a prescribed matching
alone imply no lower bound for $L_n$.

The proof of Theorem~\ref{th:main} occupies
Sections~\ref{sec:upper}--\ref{sec:sharp}. The argument for
Theorem~\ref{th:free} uses the same horizontal estimate and is given in
Sections~\ref{sec:free}--\ref{sec:cost}. Sections~\ref{sec:aggregate}
and~\ref{sec:chain} prove Theorem~\ref{th:fixed}. Its upper bound groups
corrections by degree, and its lower bound iterates the square
integral used in the free example. All constants may depend on the
fixed groups, metrics and class.

\section{Filtered coordinates and the upper estimate}\label{sec:upper}

For Sections~\ref{sec:upper} and \ref{sec:anchors} we work with a
nontrivial torsion-free group, apart from the reduction at the end of
this section. Let $G$ be the simply connected
Mal'cev completion, with Lie algebra $\g$ and lower central series
$\g_1=\g$, $\g_{i+1}=[\g,\g_i]$. Choose rational complements $V_i$
of $\g_{i+1}$ in $\g_i$. We use the lattice facts of Mal'cev theory
\cite{CG}. In particular $\Gamma_i=\Gamma\cap\exp\g_i$ is a uniform
lattice in $\exp\g_i$ and its logarithms project to a lattice in
$V_i$. Indeed the lower central ideals are rational, and one can take
a strong Mal'cev basis adapted to their flag. The associated graded
algebra on $\bigoplus_i V_i$ retains from $[V_i,V_j]$ just its
$V_{i+j}$ component. Write $\pi$ for projection of the logarithm to
$V_1$, in either group. Put
\[
 \mathcopy{\delta_R v=\sum_i R^i v_i,\qquad
 x_R(g)=\exp_\infty(\delta_{1/R}\log g),\qquad
 Q(v)=\max_i |v_i|^{1/i}.}
\]
Here $v_i\in V_i$ and the $|\cdot|$ are fixed Euclidean norms.
We also use $\delta_R$ for the induced dilation on $G_\infty$.
In the graded group $\mathcopy{d(1,\exp_\infty v)\asymp Q(v)}$ by homogeneity
and compactness of the unit level set of $Q$. We use exponential
coordinates of the first kind throughout.

For the product estimate below, compare also the bounded-list
version in \cite[Lemma~4.3]{Positive}, used there for counting
positive products. We give the argument for word increments, together
with the lattice estimate used at smaller scales.

\begin{lemma}[Products and words]\label{lem:box}
In coordinates scaled by $\delta_{1/R}$, the product of $G$ differs
from the graded product by $O(R^{-1})$ in every fixed differentiability
norm on compact sets, for $R\ge1$. If $m\le CR$ and each $a_j$ is in a
fixed compact subset of $G$, then
\begin{equation}\label{eq:prod}
 \mathcopy{x_R(a_1\cdots a_m)=
 \prod_{j=1}^m\exp_\infty(\pi a_j/R)+O(R^{-1})}
\end{equation}
in Euclidean coordinates, uniformly also for partial products.
Moreover every $g\in\Gamma$ satisfies
\begin{equation}\label{eq:box}
 \mathcopy{|g|_S\le C\bigl(1+Q(\log g)\bigr).}
\end{equation}
\end{lemma}

\begin{proof}
By the finite Baker--Campbell--Hausdorff formula, a term in layer
$i$ with total input weight $j$ is multiplied by $R^{j-i}$, where
$j\le i$. The terms with $j=i$ give the graded product. All
nonadditive terms contain both arguments. Thus on a compact set,
multiplication on the right by a scaled letter has Lipschitz constant
at most $1+C/R$, and replacing the product and the letter by the
graded ones makes a one-step error $O(R^{-2})$. The partial products
stay bounded. Indeed in layer $i$ each increment is $O(1/R)$ once
the lower layers are bounded, starting with the additive first layer.
Summing the propagated errors proves \eqref{eq:prod}.

For \eqref{eq:box}, take an integer $R\ge2$ comparable to
$1+Q(\log g)$. Suppose the residual element lies in $\Gamma_i$
with components $O(R^j)$ in layers $j\ge i$. The projections of
length-$i$ iterated commutators of letters span $V_i$, since in
that layer they are precisely the iterated Lie brackets of their
horizontal projections. Select a basis among them. Its integer span
has finite index in the projected lattice. After a bounded correction,
the required coefficients in this basis are integers $O(R^i)$.
Each is a bounded sum of products of $i$ integers of size $O(R)$,
by expansion in base $R$ with a bounded leading digit. Inside each
commutator raise the $i$ letters to these powers. This multiplies its
projection by the product and costs $O(R)$ letters. Removing these
words leaves an element of $\Gamma_{i+1}$ with the same bounds on
the remaining layers by the scaled product formula. Induction proves
the estimate.
\end{proof}

We record the elementary stability of iterated integrals used here
and later. For two continuous paths starting at zero with total
variations $\le r$ and uniform distance $\le u$, corresponding
iterated integrals of order $j$ differ by at most $C_j u r^{j-1}$
at every time. In the last integral, first change the integrand by
induction. For the change of integrator, integrate by parts and use
that the preceding integral has supremum and variation $O(r^{j-1})$.
The endpoint of a horizontal lift in a graded group is polynomial in
these integrals up to order $s$. This follows by lifting first into
the truncated tensor algebra, where the equation $dU=U\,dx$ gives
the iterated integrals by degree, and projecting the free Lie
algebra to $\gr\g$ \cite{Chen,Hall}.

\begin{proposition}[Uniform comparison]\label{prop:up}
For every fixed $C_0$, the set $x_R(\Gamma)$ approximates each point
of $B_d(1,C_0)$ within $O(R^{-1/s})$. More precisely, a point at
distance $t\le C_0$ is so approximated by $x_R(g)$ with
$|g|_S\le Rt$. Whenever $x_R(g),x_R(h)$ are in this ball,
\begin{equation}\label{eq:compare}
 \mathcopy{\left|R^{-1}\rho(g,h)-d(x_R(g),x_R(h))\right|\le C R^{-1/s}.}
\end{equation}
\end{proposition}

\begin{proof}
Follow a unit-speed minimizing horizontal curve of length $t$.
Express each horizontal velocity as a convex combination of $\pi S$
with measurable nonnegative coefficients, using a triangulation of
the polytope. For each letter, take the integer part of $R$ times its
cumulative coefficient integral. Emit that letter whenever its integer
part increases, breaking ties in a fixed order. There are at most
$Rt$ letters. The horizontal polygon with these steps divided by $R$
stays within $O(1/R)$ of the original projection, by the bounded
rounding error for each letter. For a continuous common parametrization
pause the curve at the crossing times and draw the corresponding steps
while it is paused. Both variations are bounded. The iterated-integral
estimate and \eqref{eq:prod} give Euclidean endpoint error $O(1/R)$.
On compact sets this gives $d$-error $O(R^{-1/s})$, by taking a
relative product and using $Q$.

For $x_R(g)$ bounded, apply this construction to $x_R(g)$ itself,
obtaining $w$. The scaled logarithm of $w^{-1}g$ is $O(1/R)$,
so its layer $i$ before scaling is $O(R^{i-1})$.
By \eqref{eq:box} the correction costs $O(R^{1-1/s})$. In the other
direction a shortest word for $g$ has length $O(R)$ by
\eqref{eq:box}. Its horizontal polygon has length at most $|g|_S/R$,
and \eqref{eq:prod} bounds the endpoint error as before. This proves
\eqref{eq:compare} from the identity. Apply it to $g^{-1}h$ and use
the $O(1/R)$ coordinate error in its relative product to conclude.
\end{proof}

For $R=n$, the image of the word ball lies within $\mathcopy{O(n^{-1/s})}$ of
$D$ by cutting minimizing curves at length one. In the reverse
direction Proposition~\ref{prop:up} supplies points in the word ball
itself. Relating points within a sufficiently large constant times
$\mathcopy{n^{-1/s}}$ in these coordinates gives \eqref{eq:upper}.
If $\Gamma$ has torsion, its torsion subgroup is finite and normal.
Projection onto the torsion-free quotient maps word balls onto word
balls for the projected letters and changes distances by at most the
maximum length in the kernel. The scaled cost is $O(1/n)$, and the
quotient has class at most $s$. The finite case has a one-point limit.

\section{Recovering horizontal coordinates from distances}\label{sec:anchors}

The estimate \eqref{eq:compare} alone loses precisely the power that
a lower bound must detect. We need a region of directions where the
error in word length is bounded before scaling. For a facet of
$\conv(\pi S)$ write $\ell$ for its supporting functional, normalized
to have maximum one.

\begin{lemma}[An open set for each facet]\label{lem:sector}
For each such $\ell$ there are a point $b$ with $0<d(1,b)<1/3$ and an
open neighborhood $U$ of $b$ such that $d(1,x)=\ell(\pi x)$ on $U$
and, uniformly for $R\ge1$,
\begin{equation}\label{eq:facet}
 \mathcopy{x_R(g)\in U\quad\Longrightarrow\quad
 0\le |g|_S-\ell(\pi g)\le C .}
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal V$ consist of the projected letters in the facet.
They span $V_1$ linearly. The span of $\Ad(p)v$ for
$v\in\mathcal V$ and all products $p$ of positive-time exponentials
of these vectors, including the empty product, is the whole graded
algebra. Indeed this span contains $V_1$, and prepending a factor
shows invariance under $\Ad(\exp_\infty(t v))$ for $t>0$.
Differentiating at zero gives invariance under brackets with $V_1$.

There is therefore a finite list $v_1,\ldots,v_k$ in $\mathcal V$
such that the map
\[
 \mathcopy{(t_1,\ldots,t_k)\longmapsto
       \exp_\infty(t_1v_1)\cdots\exp_\infty(t_kv_k)}
\]
is a submersion at some strictly positive vector of times. To see
this, right trivialize the differential. Its columns are the adjoint
images of the directions by the preceding products. Extending a word
preserves the columns already obtained. From any current endpoint $p$,
the possible new columns span the image under $\Ad(p)$ of the whole
algebra, so a proper span can be enlarged. This terminates in finitely
many extensions.

Dilating the times down and taking a local section gives a neighborhood
$U_0$ of a point $b$ as in the statement, with bounded positive times
for the same list throughout $U_0$. The sum of the times at $x$ is
$\ell(\pi x)$, a lower bound on the length of any curve there.
Choose $q\in(0,1)$ small and $b\in U\Subset U_0$ so that
$x(\delta_q b)^{-1}$ ranges in a compact subset of $U_0$ for $x\in U$.

Given $x=x_R(g)\in U$, use the section at $x(\delta_q b)^{-1}$.
Multiply each time by $R$, round down, and take that many copies
of the corresponding letter. The resulting word $w$ has length
$\ell(\pi w)$. By \eqref{eq:prod} and smoothness for the fixed list,
\[
 \mathcopy{x_R(w)=x(\delta_q b)^{-1}+O(R^{-1}),\qquad
 x_{qR}(w^{-1}g)=b+O_q(R^{-1}).}
\]
The second assertion uses the scaled product estimate and the identity
$x_{qR}=\delta_{1/q}x_R$. It does not require a dilation automorphism
of $G$. Above a fixed scale the residual point lies back in $U$.
Repeat at scale $qR$ until a bounded scale is reached. The last
residual belongs to a fixed finite set by discreteness. All preceding
lengths add \emph{exactly} under $\ell\pi$, so only the last residual
costs a bounded excess. The lower bound follows from
$\ell(\pi \sigma)\le1$ for each letter $\sigma$.
\end{proof}

\begin{proposition}[Horizontal estimate]\label{prop:anchor}
Suppose maps $\Phi_n:A_n\to G_\infty$ have distortion at most
$\eta_n$, where $1/n\le\eta_n\to0$. After passage to a subsequence
and composition with isometries of $G_\infty$, they fix $1$ and there
is a fixed open neighborhood $O$ of $1$ in the open unit ball with
\begin{equation}\label{eq:horizontal}
 \mathcopy{|\pi\Phi_n(g)-\pi x_n(g)|\le C\eta_n
 \qquad(x_n(g)\in O).}
\end{equation}
If the original maps take values in $D$ with $C_0\eta_n$-dense image
there, the normalized images are $C_0\eta_n$-dense on a fixed
neighborhood of $1$.
\end{proposition}

\begin{proof}
First translate the image to fix $1$. The finite graphs
$\{(x_n(g),\Phi_n(g)):g\in A_n\}$ lie in a compact set.
A Hausdorff limit along a subsequence is the graph of an
isometric embedding of $D$ by Proposition~\ref{prop:up}. In
particular the image of the open unit ball is open by invariance
of domain. The isometry theorem of Le Donne and Ottazzi
\cite[Theorem 1.1]{LO} identifies this restriction with a group
automorphism, since it fixes $1$. The automorphism is a global
isometry. Local distance preservation translates to all points, and
subdivision of rectifiable curves for the map and its inverse gives
both inequalities. Compose with its inverse. We now have
$d(\Phi_n(g),x_n(g))\to0$ uniformly. Only this qualitative conclusion
has been used so far.

In the density assertion, take a further subsequence on which the
original images of $1$ converge to $p\in D$. Before normalization
the limiting map is onto $D$ and takes the open unit ball onto
itself by invariance of domain applied in both directions.
Here the interior of $D$ is precisely the open ball, by dilations.
In particular $p$ is interior. Translating by the varying images of
$1$ and applying the fixed inverse automorphism thus leaves a fixed
neighborhood covered to the asserted accuracy.

For each facet take a point $b_n$ of the word ball with
$x_n(b_n)\to b$ as in Lemma~\ref{lem:sector}. After shrinking $O$,
both $x_n(g^{-1}b_n)$ and $\Phi_n(g)^{-1}\Phi_n(b_n)$ lie in $U$
for all $x_n(g)\in O$ and large $n$. This follows from the qualitative
convergence and the scaled product formula. Consequently
\[
 \mathcopy{\ell(\pi\Phi_n(b_n)-\pi\Phi_n(g))
   =\frac{\rho(g,b_n)}n+O(\eta_n)
   =\ell(\pi x_n(b_n)-\pi x_n(g))+O(\eta_n).}
\]
Subtract the equality for $g=1$. The coordinates of the reference point
cancel, leaving an error of order $\eta_n$ regardless of its rate of
convergence. The finitely many facet
normals span the dual space because the polytope is bounded.
Taking a common $O$ proves \eqref{eq:horizontal}.
\end{proof}

\begin{lemma}[Rescaling inside the ball]\label{lem:inside}
With the normalization of Proposition~\ref{prop:anchor}, let
$r_n\to0$ and $\eta_n/r_n\to0$. If $x_{nr_n}(g_n)\to v$, then
\begin{equation}\label{eq:inside}
 \mathcopy{\delta_{1/r_n}\Phi_n(g_n)\longrightarrow v .}
\end{equation}
\end{lemma}

\begin{proof}
Write $R=nr_n\to\infty$. All points with $x_R(g)$ in a fixed bounded
set belong to the domain for large $n$ by \eqref{eq:box}, and
$x_n(g)=\delta_{r_n}x_R(g)$ lies in $O$. On any fixed closed ball
about $1$ in the new coordinates, the graph argument gives
subsequential isometric limits. For coverage up to its boundary
approximate interior points first. Alternatively, choose one
approximating sequence at each member of a countable dense set of
$G_\infty$ and take a diagonal subsequence. Proposition~\ref{prop:up}
and the rescaled distortion $\eta_n/r_n$ give a distance-preserving
map on this set that extends to $G_\infty$, and force the same limit
on every converging sequence of input points.

The limit fixes $1$ and preserves $\pi$ by \eqref{eq:horizontal}.
It is a group automorphism by the same open-set theorem. Its
differential preserves $V_1$, since a one-parameter subgroup with
a nonzero component of weight $i>1$ has distance from the identity
at least a positive multiple of $|t|^{1/i}$ near zero and cannot be
Lipschitz. On $V_1$ the differential is therefore the identity.
Brackets generate all layers, proving that every such limit is the
identity. This proves \eqref{eq:inside}.
\end{proof}

\section{Central products and the sharp lower bound}\label{sec:sharp}

For $p\ge3$ let $\mathsf{L}_p$ be the standard filiform group of dimension
$p$, with one derivation acting by a single nilpotent Jordan block
on an abelian ideal of dimension $p-1$. Put $\mathsf{L}_2=\R^2$.
For $s\ge3$ use the central product
$G_s=\mathsf{L}_{s+1}\times_Z \mathsf{L}_s$ of \cite{LIPT}. In its algebra take vectors
\[
 \mathcopy{A,B_1,\ldots,B_s,\quad C,D_1,\ldots,D_{s-1},
 \qquad B_s=D_{s-1}=Z .}
\]
The only nonzero brackets of basis vectors, up to sign, are
\[
 \mathcopy{[A,B_i]=B_{i+1}\ (1\le i<s),\qquad
 [C,D_i]=D_{i+1}\ (1\le i<s-1).}
\]
Take the exponentials of $A,B_1,C,D_1$ and their inverses for $S_s$.
They generate a lattice. Indeed the two acting coordinates range
over $\Z^2$, and the ideal lattice is the additive span of
$e^{j\,\mathrm{ad} A}B_1$ and $e^{j\,\mathrm{ad} C}D_1$ for
$j\in\Z$. Finite differences span the ideal over $\R$, and all
denominators divide $s!$.

The vector $Z$ has weight $s$. The bracket producing it in the
second factor thus vanishes in degree $s-1$ in the graded algebra.
The graded group is $\mathsf{L}_{s+1}\times \mathsf{L}_{s-1}$ with distance $d_L+d_R$,
the sum of the two sub-Finsler distances. Indeed the norm on the
four axes is $\ell^1$, so lengths add under projection and the
reverse inequality follows by concatenation.

\begin{proof}[Proof of the lower bound in Theorem~\ref{th:main}]
Use the commutator convention $[a,b]=aba^{-1}b^{-1}$. Put
$\mathcopy{m=\lfloor cn\rfloor}$, $w_0=\exp(mD_1)$ and
$w_{j+1}=[\exp(mC),w_j]$. Since the ideal is abelian,
\begin{equation}\label{eq:comm}
 \mathcopy{\log w_{s-2}=(e^{m\,\mathrm{ad} C}-1)^{s-2}mD_1=m^{s-1}Z .}
\end{equation}
There are $3\cdot2^{s-2}-2$ segments in the expanded word, counting
each signed power as one segment before cancellations. Each has
word length exactly $m$ by projection to the abelianization.

If the asserted lower bound failed asymptotically, there would be a
subsequence with $L_n=o(r_n)$ for $\mathcopy{r_n=n^{-1/s}}$. Select one image
per point in correspondences of distortion $o(r_n)$, enlarging the
error bound to $\eta_n\ge1/n$ if necessary. Apply
Proposition~\ref{prop:anchor} and then fix $c>0$ small enough that all
segment endpoints have $x_n$ in $O$ and belong to the word ball.
This is possible by \eqref{eq:prod} or Proposition~\ref{prop:up}.

In the image of each segment the distance is at most $m/n+\eta_n$.
The right factor alone contributes at least $m/n-O(\eta_n)$ by
\eqref{eq:horizontal}, since the segment projects onto a single
right axis. Hence the left factor moves by $O(\eta_n)$ on that
segment. By the triangle inequality the final left component is at
distance $o(r_n)$ from $1$. But
\[
 \mathcopy{x_{nr_n}(w_{s-2})\longrightarrow \exp_\infty(c^{s-1}Z)}
\]
by \eqref{eq:comm}. This is a nonidentity point of the left factor,
contradicting Lemma~\ref{lem:inside}.

For $s=2$ take the product of the Heisenberg group $[A,B_1]=Z$
and the line with generator $C$. Use the exponentials of
$A,B_1,C,C+Z$ and their inverses. The two segments
$\exp(m(C+Z))\exp(-mC)=\exp(mZ)$ give the same contradiction at
$\mathcopy{r_n=n^{-1/2}}$. For $s=1$ use $\Z$ with its usual generators.
A correspondence of distortion less than $1/n$ would split the
interval $[-1,1]$ into finitely many nonempty sets separated by a
positive distance. Connectedness rules this out. In every case the
finitely many smaller radii are absorbed by reducing $c_s$, since
a finite metric space cannot be isometric to the nontrivial limit
ball.
\end{proof}

The argument for $s\ge2$ used no density of the images. It bounds
even the distortion of maps into the entire cone. In the free case
we will use density once, to choose a particular word.

\section{Two area increments in a free nilpotent group}\label{sec:free}

In Theorem~\ref{th:free} the two letters with the same horizontal
projection can be interchanged at no cost. We use this fact twice.
At intermediate times we compare the two transverse letters in the
area coordinate. At the final time we compare four transverse
letters in its square. The latter comparison requires a much
smaller endpoint error. Section~\ref{sec:word} constructs the
modified word to achieve precisely that error.

\subsection{The lattice and its coordinates}

Realize the free nilpotent group $G$ in the associative tensor algebra on
$Y,X_1,X_2$ truncated after degree $s$. It consists of the exponentials
of Lie polynomials with zero constant term. For a word $w$ in these
symbols write $[w]p$ for its coefficient in the tensor $p$, and $\nu(w)$ for
the number of $X$'s, called its transverse degree. The product rule
is $[w](pq)=\sum_{uv=w}[u]p[v]q$. Products of coordinate functions
are given by the shuffle rule, with multiplicities and total degree
at most $s$. Indeed the coproduct sending a letter $a$ to
$a\otimes1+1\otimes a$ sends Lie polynomials to primitive elements.
Exponentiating gives the shuffle identities degree by degree.

We give a convenient integral choice of the extra generator.
Basic group commutators through weight $s$ have as leading logarithms
the corresponding Hall brackets. The Hall basis and collection
theorems \cite{Hall} identify the group generated by the letter
exponentials in this model with the free nilpotent group. Indeed
collection gives spanning by ordered products of integral powers,
and the leading terms give uniqueness in successive weights.
The same coordinates with real exponents parametrize $G$. Reducing
them in increasing weight modulo one by left multiplication exhibits
a compact set meeting every lattice coset.

\begin{lemma}[Integral area increments]\label{lem:integer}
For $B=(s!)^2$, both $\exp(Y+BZ)$ and $\exp(BZ)$ belong to $\Gamma$,
and the latter belongs to the subgroup generated by the two transverse
letter exponentials.
\end{lemma}

\begin{proof}
Use the filtered substitution $a\mapsto\log(1+a)$ on every letter
in the truncated tensor algebra. It is the identity on the associated
graded algebra. It sends $\exp(\pm a)$ to $(1+a)^{\pm1}$, with
integral coefficients. Conversely, if the image of $p\in G$ has
integral coefficients, its first nonconstant homogeneous term
is an integral tensor and a rational Lie polynomial. Indeed it is
the leading term of $\log p$ and the Lie subspace has a rational
basis. Its Hall coefficients are integers. To see this, the ordered
products of Hall brackets span the tensor algebra integrally by
interchanging adjacent factors and collecting their bracket in the
integral Hall basis. The new bracket shortens the product, and
a swap reduces the number of inversions. These products are
independent over $\mathbb Q$ by the Poincar\'e--Birkhoff--Witt theorem.
Thus a Lie element in the integral tensor algebra is in the
integral span of the single brackets. Remove this leading term by
multiplication by powers of basic group commutators. Integrality
persists, so induction to degree $s$ proves $p\in\Gamma$.

In the substituted series of $\exp(Y+BZ)$, terms independent of $B$
sum to $1+Y$. Every other term of degree $m\le s$ contains a factor
$B$. The denominators from the logarithms divide $m!$, since
$d_1\cdots d_j$ divides $d_1!\cdots d_j!$ and this divides $m!$
when $\sum d_i=m$. The outer exponential contributes a further
factorial dividing $m!$. Thus $B$ clears all these denominators.
Setting $Y=0$ gives the transverse assertion by the same argument.
\end{proof}

We use $b_0=B$ for the transverse increment. The proof works with
any fixed positive integers $B,b_0$ for which $\exp(Y+BZ)\in\Gamma$
and $\exp(b_0 Z)$ lies in the transverse subgroup.

Write $y=[Y]$, $x_i=[X_i]$ and $F=[X_1X_2]$. On a linear combination
of coordinates, $I$ appends a final letter $Y$ to each word. Products
are expanded by shuffling before $I$ is applied. Along paths with
left logarithmic differential $Y\,dy+\sum X_i\,dx_i+Z\,dz$ we have
\begin{equation}\label{eq:area}
 \mathcopy{dF=x_1\,dx_2+dz,\qquad d(Ia)=a\,dy .}
\end{equation}
These follow by right multiplication by the incremental exponential,
since no term of $Z$ ends in $Y$. In particular $dz=0$ along a
horizontal curve of the cone. We use $\J$ for ordinary integration
from zero in the parameter $t$.

\subsection{Scales and comparison of short increments}

Suppose \eqref{eq:free} fails. Since $L_n(\Gamma,S)>0$ at each
finite radius, we can pass to a sequence $n\to\infty$ along which
$L_n(\Gamma,S)=o(\eps\Lambda)$, where
\[
 \mathcopy{\eps=n^{-1/2},\qquad \Lambda=\eps^{-1/(12s)},\qquad \lambda=\eps^{1/s}.}
\]
We separate the assumed distortion from the scale used in the proof.
Set
\begin{equation}\label{eq:scales}
 \mathcopy{K=\max\{1,L_n(\Gamma,S)/\eps\},\qquad
 L=\sqrt{K\Lambda},\qquad
 \Delta=\eps K,\qquad \zeta=\eps L .}
\end{equation}
Thus $1\le K=o(L)$, $L\to\infty$ and $L=o(\Lambda)$. In particular
$L^{12}\lambda=(L/\Lambda)^{12}\to0$. We shall use precisely this
last smallness in \eqref{eq:exponents}.
There are maps into $D$ with distortion $O(\Delta)$ and
$O(\Delta)$-dense image, by selection from correspondences.
In fact two possible images of the same point are within the
distortion. Normalize as in Proposition~\ref{prop:anchor}. In its neighborhood
$O$, replace each image by
\[
 \mathcopy{\Phi_n(g)\exp\big(\pi x_n(g)-\pi\Phi_n(g)\big).}
\]
This is a horizontal move of length $O(\Delta)$ by \eqref{eq:horizontal}.
It fixes the image of $1$, and the distortion and local density
errors are still $O(\Delta)$. Denoting the new map by the same letter,
we have the exact identity
\begin{equation}\label{eq:match}
 \mathcopy{\pi\Phi_n(g)=\pi x_n(g)\qquad(x_n(g)\in O).}
\end{equation}
In the next two lemmas take $x_n(g),x_n(h)$ in a fixed compact
neighborhood of $1$ contained in $O$. Here $x_n=\delta_{1/n}$ is a
homomorphism.
The automorphism $\LL_\eps$ multiplies each $X_i$ by $\eps$ and
fixes $Y$. We use enlarged input and output coordinates
\[
 \mathcopy{U(g)=\LL_\eps^{-1}x_n(g),\qquad
 P(g)=\LL_\eps^{-1}\Phi_n(g).}
\]
The two positive longitudinal letters in the enlarged input are
$\exp((Y+bZ)/n)$ with $b=0,B$. Each transverse letter becomes
$\exp(\pm\eps X_i)$.

\begin{lemma}[Short increments]\label{lem:short}
Suppose $\Delta\le r=o(1)$ and $d(1,x_n(g^{-1}h))\le Cr$.
For every nonempty word $w$ of length $j\le s$,
\begin{equation}\label{eq:short}
 \mathcopy{\left|[w]\big(\Phi_n(g)^{-1}\Phi_n(h)-x_n(g^{-1}h)\big)\right|
 \le C_w\Delta r^{j-1}.}
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:box} for $S_0$ there is a word from $g$ to $h$ of
length $O(nr)$ in $S_0$. Its projected polygon lifts exactly to the
scaled input path. Divide the word into blocks of $\mathcopy{\lceil n\Delta\rceil}$
letters with a possible shorter last block. All boundary points
remain inside $O$ and the word ball for large $n$, by the interior
margin and Proposition~\ref{prop:up}. Join their images by horizontal
minimizers. The lengths for each block on both sides are $O(\Delta)$
and the sums are $O(r)$. Translate both paths to start at $1$ and
synchronize their block boundaries. Their horizontal projections
agree at the boundaries by \eqref{eq:match}, so the length bound
keeps them within $O(\Delta)$ in between. The iterated-integral
estimate of Section~\ref{sec:upper} gives \eqref{eq:short}.
\end{proof}

\begin{lemma}[Transfer on a short interval]\label{lem:transfer}
Let $k=2$ or $4$ and $L^{-2}\lesssim H\le1$. Assume that $g,h$
have the same longitudinal coordinate and that every nonconstant
coefficient of $\delta_{1/H}x_n(g^{-1}h)$ is
$O((\eps/\sqrt H)^k)$. Assume also that all purely transverse
coefficients of length $l<k$ in $U(g),P(g)$ are $O(L^l)$.
For $w=X_{i_1}\cdots X_{i_k}Y^{s-k}$,
\begin{equation}\label{eq:transfer}
 \mathcopy{H^{k-s}\left|[w]\big(P(h)-P(g)-U(h)+U(g)\big)\right|
 \le C L H^{k/2-1+k/(2s)}\eps^{1-k/s}.}
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 \mathcopy{r=H(\eps/\sqrt H)^{k/s},\qquad
 \chi=\eps L/r=L H^{-1+k/(2s)}\eps^{1-k/s}.}
\]
Then $\chi\lesssim L^3\lambda=o(1)$, so $\Delta=o(r)$ and $r=o(1)$.
Taking the logarithm in the hypothesis preserves the coefficient
bound. The homogeneous norm estimate gives $d(1,x_n(g^{-1}h))=O(r)$.
In either relative product before enlargement, coefficients of
length $j$ are $O(r^j)$, by homogeneity and Lemma~\ref{lem:short}.

Use $\mathcopy{p'-p=p(p^{-1}p'-1)}$ for the output and the input.
The empty prefix contributes at most
\[
 \mathcopy{C H^{k-s}\eps^{-k}\Delta r^{s-1}\le C H^{k/2}\chi}
\]
to the left hand side of \eqref{eq:transfer}, since
$r^s=H^{s-k/2}\eps^k$. For a prefix of length $1\le l<k$ we
bound each product separately by
\[
 \mathcopy{C H^{k-s}L^l\eps^{-(k-l)}r^{s-l}
   =C H^{k/2}\chi^l .}
\]
Every longer proper prefix leaves a nonempty suffix of $Y$'s.
Its coefficient in either relative product vanishes, being a
divided power of the zero longitudinal increment by \eqref{eq:match}.
This proves the bound.
\end{proof}

The need for a positive exponent of $\eps$ in \eqref{eq:transfer}
with $k=4$ explains the restriction $s\ge5$. The order of the letters
also matters. We square $F$ before
appending the $Y$'s. In class five, for instance, the shuffle rule gives
\[
 \mathcopy{I(F^2)=2[X_1X_2X_1X_2Y]+4[X_1X_1X_2X_2Y].}
\]
Both words allow the $k=4$ estimate. Their common last letter turns
the square into an integral with respect to the longitudinal coordinate.

\section{Choosing a word and changing its area}\label{sec:word}

\subsection{Pulling back a straight endpoint}

Fix $T>0$ sufficiently small. By the density assertion of
Proposition~\ref{prop:anchor} there is $g_n$ with
\begin{equation}\label{eq:pullback}
 \mathcopy{d(\Phi_n(g_n),\exp(TY))=O(\Delta).}
\end{equation}
Choose a shortest $S$-word for $g_n$. Its length $M$ satisfies
$M/n=T+O(\Delta)$, and its $Y$ displacement divided by $n$ is
$T+O(\Delta)$ by \eqref{eq:match}. Indeed the length estimate
follows from distortion and \eqref{eq:pullback} alone. It puts all
prefixes in the neighborhood required by \eqref{eq:match}, by \eqref{eq:prod} for $T$ small. Thus the number of transverse letters plus
twice the number of negative longitudinal letters is $O(n\Delta)$.

Space the $M$ letters evenly on $[0,T]$. Use superscript $0$ for
this original word. At time $t$ take the prefix of completed letters,
and write $U^0(t),P^0(t)$ for the enlarged input and output.
For integration in the input we also use the continuous exponential
arcs of the letters. The common longitudinal coordinate $y$ of
these arcs satisfies
\begin{equation}\label{eq:clock}
 \mathcopy{\int_0^T|\dot y-1|\,dt=O(\Delta),\qquad
 \sup_{[0,T]}|y(t)-t|=O(\Delta).}
\end{equation}
In fact the longitudinal speed on a positive letter is $M/(nT)$.
The variation of the transverse input is $O(K)$, and the total
variation of the area control $z$ in \eqref{eq:area} is bounded.

We shall change some positive longitudinal letters and insert
transverse words at letter boundaries. Insertions are read with
the clock stopped and are counted in the prefix at their boundary.
Their net first-layer displacement will be zero. No insertion is
made at time zero. We write $U(t),P(t)$ for the modified samples.
There is no assertion that an output sample path is horizontal.

\subsection{Two scales suffice}

The following construction produces an almost linear change of area
on an interval. It works for every ordering of the two positive
letters. Constants in the cost estimates are independent of the
small fixed parameter $\theta\in(0,1/4)$.

\begin{lemma}[Choice of letters]\label{lem:two}
There is an interval $J\subset[T/4,T/2]$ of length $H$ with a
partition into $N$ equal cells of length $h=H/N$, where
\begin{equation}\label{eq:mesh}
 \mathcopy{H\gtrsim L^{-2},\qquad NH\asymp L^2,\qquad
 N\lesssim L^4,\qquad h\gtrsim L^{-6}.}
\end{equation}
By switching positive letters in $J$ and inserting at most $N$
real factors $\exp(d_i Z)$ in enlarged coordinates, one can arrange
that the resulting change $f$ in $F$ has bounded variation and
\begin{equation}\label{eq:ramp}
 \mathcopy{|f(t)-c(t-\inf J)|\le C|c|h\qquad(t\in J)}
\end{equation}
with one of the following choices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c=B\theta$ and no insertions,
\item $c=-B$ and $\sum_i|d_i|\le 2B\theta H$.
\end{enumerate}
The total absolute size of the changes of the area control,
including the insertions, is $O(H)$.
\end{lemma}

\begin{proof}
For this argument assign a letter to the cell containing its
completion, with cells open on the left and closed on the right. Take $f$ to
include each jump at its time of insertion. Start with
$J_0=[T/4,T/2]$, of length $H_0$, and
$\mathcopy{N_0=\lceil L^2/H_0\rceil}$ equal cells of length $h_0$.
If every cell has at least $\theta n h_0$ positive letters of type
$b=0$, take $J=J_0$, $N=N_0$. Switch $\mathcopy{\lfloor\theta n h_0\rfloor}$
of them per cell to type $B$. The area change increases by $B/n$
per switch. At cell boundaries the total rounding error is at most
$BN_0/n$, and within a cell the additional error is at most
$B\theta h_0$. This gives (i), since $N_0/n=o(h_0)$ for fixed
$\theta$. Replacing completed letters by continuous arcs changes
the estimate by at most $B/n$.

Otherwise take for $J$ a deficient cell. Then $\mathcopy{H=h_0\asymp L^{-2}}$.
Divide it into $\mathcopy{N=\lceil L^2/H\rceil}$ cells and change every positive
letter of type $B$ there to type zero. If cell $i$ contains $r_i$
such letters, insert
\[
 \mathcopy{d_i=B(r_i/n-h)}
\]
at the last letter boundary in that cell, which exists since
$nh\to\infty$. Each cell now contributes
$-Bh$ exactly. For the total expense, the number of all completions
in each cell differs from $nh$ by $O(n\Delta h+1)$. The letters
other than positive type $B$ in $J$ number at most
$\theta nH+O(n\Delta)$. Hence
\[
 \mathcopy{\sum_i |r_i/n-h|\le\theta H+O(\Delta+N/n)\le2\theta H}
\]
for all sufficiently large $n$. Also $r_i/n\le 2h$, so the
oscillation on a cell is $O(Bh)$. The change within an incomplete
letter differs from its sampled change by at most $B/n$, including
the boundary cells of $J$. This proves (ii) and the claimed bounds.
In either case \eqref{eq:area} applies because $x_1,x_2$ and $y$
are unchanged.
\end{proof}

\subsection{Cancellation in a short interval}

We cancel the first variation in every coordinate at once. Two
choices matter. We first round the initial insertions and only
then compute the variation. We also stop the comparison just past
the changed letters, so the relevant longitudinal length is $H$.

Take $t_-$ one slot before the first slot meeting $J$ and $t_+$
one slot after the last, both at letter boundaries. The interval $[t_-,t_+]$ has
length $H+O(1/n)$ and all changes will be strictly inside it.
Let $g^0(t),g(t)$ be the two sampled prefixes in the lattice and put
\[
 \mathcopy{R(t)=\delta_{1/H}x_n\big(g^0(t)^{-1}g(t)\big),\qquad
 \mu=\frac{1}{nH}=\frac{\eps^2}{H}.}
\]
We use the sum of absolute tensor coefficients as norm, denoted by
$\mathcopy{\|\cdot\|}$. It is submultiplicative in the truncated algebra.

\begin{lemma}[Terminal cancellation]\label{lem:variation}
One can implement the insertions of Lemma~\ref{lem:two} by lattice
words and use at most $D_s=1+\sum_{j=0}^s3^j$ additional insertions,
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The actual change $f$ in the enlarged area satisfies
$\mathcopy{\|f\|_\infty+\Var f=O(H)}$. On an interval $\mathcopy{J'}$ in the first half
of $J$, of length $\ell\gtrsim_s H$, there is an affine function
$a$ of slope $c$ from Lemma~\ref{lem:two} such that
\begin{equation}\label{eq:line}
 \mathcopy{\sup_{J'}|f-a|\le C |c|h .}
\end{equation}
Each insertion is represented by a pure $Z$ arc at fixed time.
This preserves its entire group increment. No sample inside the
insertion is used.
\item The total insertion length divided by $\sqrt n$ is $O(1)$
in case \textup{(i)} and at most $\mathcopy{C+C'\sqrt\theta\,L}$ in
case \textup{(ii)}, with constants independent of $\theta$.
\item We have the bounds
\begin{equation}\label{eq:relative}
 \mathcopy{\sup_{t_-\le t\le t_+}\|R(t)-1\|\le C\mu,\qquad
 \|R(t_+)-1\|\le C\mu^2 .}
\end{equation}
Let $U_v$ denote the modified enlarged input when all changes in
the logarithms, including the final lattice insertions, are multiplied
by $v$. Let $D_{H,L}$ divide $Y$ by $H$ and each $X_i$ by $L$.
Then, with $\mathcopy{\bar R_v(t)=D_{H,L}\big(U^0(t)^{-1}U_v(t)\big)}$,
\begin{equation}\label{eq:firstvar}
 \mathcopy{\left\|\left.\frac{d}{dv}\bar R_v(t_+)\right|_{v=0}\right\|
 \le C/(nL^2).}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For each initial insertion $d_i$, first round to the nearest
multiple of $b_0/n$. The change in their total absolute mass and
the uniform error in the area are at most $b_0N/n=o(h)$.
We work henceforth with these rounded values. The relative
products have a common prefix through $t_-$, which cancels.

Apply $D_{H,L}$ to the enlarged factors in this interval. The
sum of norms of the original logarithms is $O(1)$, since the total
absolute longitudinal motion is $O(H)$, the transverse variation
is $O(K)$ and the area control has variation $O(H)$. Hence all
consecutive products and their inverses are bounded. The logarithms
of individual longitudinal letters in these coordinates have norm
$O(\mu)$. A change of enlarged area $d$ adds $dZ/L^2$ to a logarithm
or inserts that logarithm. The total of $|d|$ is $O(H)$.

Factor the original product in this interval, in the new coordinates,
as $U_l V_l$ at a boundary $l$. The endpoint derivative of a unit
insertion in the original enlarged area is $W_l/L^2$, where
$W_l=U_l ZV_l$. For a switch immediately after this boundary, the
derivative is
\[
 \mathcopy{\frac{d}{L^2}\int_0^1
 U_l\exp(uA)Z\exp((1-u)A)V_{l+1}\,du,\qquad
 A=\frac{Y}{nH}+\frac{bZ}{n L^2},}
\]
with $d=\pm B/n$ and $b$ the original type. Since
$V_l=\exp(A)V_{l+1}$ and $\mathcopy{\|A\|=O(\mu)}$, replacing it by
$dW_l/L^2$ costs $O(|d|\mu/L^2)$. Thus the derivative is
$L^{-2}\sum_l e_l W_l$ up to $O(H\mu/L^2)=O(1/(nL^2))$, with
$\sum|e_l|=O(H)$.

If this sum of absolute values is positive, divide the negative
sum of vectors by it. Carath\'eodory's theorem in the tensor space
expresses the result as a convex combination of at most $D_s$ of
the signed vectors $\pm W_l$ at these same boundaries. Restoring
the scale gives additional insertions of total absolute mass
$O(H)$ cancelling the displayed sum. If the mass is zero, none are
needed. Round only these additional parameters to the lattice
mesh $b_0/n$. This costs $O(1/(nL^2))$ in the derivative, with
no factor $N$. Left multiplication by the bounded inverse of the
original product gives \eqref{eq:firstvar}.

For every $j\ge1$ the coefficient of $v^j$ in $\bar R_v(t)$
is $O((H/L^2)^j)$ and contains only words of transverse degree
at least $2j$. Indeed each power of $v$ comes with a $Z$, and
expanding the exponentials in norm is bounded coefficientwise by
$C\exp(C |v|H/L^2)$. To pass from $\bar R_1(t)$ to $R(t)$ multiply
each $X_i$ by $\sigma=\eps L/H=o(1)$ and leave $Y$ fixed.
Thus the terms of order $j$ cost $O((\sigma^2 H/L^2)^j)=O(\mu^j)$.
At $t_+$ the linear term costs only $O(\sigma^2/(nL^2))=O(\mu^2)$
by \eqref{eq:firstvar}. This proves \eqref{eq:relative}.

For a rounded parameter $\widehat d$ the unscaled insertion
$\exp(n\widehat d Z)$ belongs to the transverse lattice by
Lemma~\ref{lem:integer}. Its cost is $O(1+\sqrt{n|\widehat d|})$
by \eqref{eq:box} there. In case (ii) the rounded initial mass is
at most $3B\theta H$ for large $n$. Cauchy--Schwarz bounds the
sum of its square roots by $\sqrt{3B\theta NH}$. The additional
locations contribute $O(\sqrt H)$, and $(N+D_s)/\sqrt n=o(1)$.
This proves (ii). The total variation of $f$ is $O(H)$ by the
absolute mass bound. On the middle half of a longest gap between
additional locations in the first half of $J$, the extra area is
constant. This interval has length at least $H/(4D_s+4)$. Absorb
the constant in the intercept of the line in \eqref{eq:ramp}.
This proves (i), since the initial rounding error is $o(h)$ for
each fixed $\theta$.
\end{proof}

\section{From the terminal square to interval estimates}\label{sec:square}

We first recover the first integrals of the area and of the
squared transverse coordinates from comparisons at every sample.
We then recover the integral of the squared area from a single
comparison at $t_+$. The paths used for different intervals need
not agree, even where the intervals overlap.

\subsection{Horizontal paths between samples}

The total extra length divided by $n$ is $O(\zeta)$ by
Lemma~\ref{lem:variation}. Thus for $T$ small all prefixes still
lie in the interior region of \eqref{eq:match}. For $0\le u<v\le T$
join $P(u)$ to $P(v)$ by the enlargement of a horizontal minimizer
between the corresponding images. Parametrize at constant speed on
$[u,v]$ before enlargement. Write a star for evaluation along this
path. With $x=(x_1,x_2)$ and variation in $\ell^1$,
\begin{equation}\label{eq:connector}
 \mathcopy{\int_u^v|\dot y_*-1|\,dt\le C\zeta,\qquad
 \Var_{[u,v]} x_*\le
 \begin{cases}
 C_0K &\text{in case (i)},\\
 C_0K+C_1\sqrt\theta\,L &\text{in case (ii)} .
 \end{cases}}
\end{equation}
Indeed the length before enlargement is at most $v-u+O(\Delta)$
plus the insertion lengths divided by $n$, by the spacing of the
letters and distortion. The $y$-increment is $v-u+O(\Delta)$ by
\eqref{eq:match} and \eqref{eq:clock}. Subtracting it from the
length bounds the transverse variation before enlargement, since
the horizontal norm is $\ell^1$. By constant speed the integral of
$(\dot y_*-1)_+$ is bounded by the positive part of the excess of
the length over $v-u$. The signed increment controls the other
part. This proves \eqref{eq:connector} even for arbitrarily short
intervals, with constants independent of $\theta$.

For $P^0$ the clock error is $O(\Delta)$ and the variation is $O(K)$.
In particular,
\[
 \mathcopy{y(P(t))=y(P^0(t))=t+O(\Delta).}
\]
Prepending a path from $1$ to the first sample shows that all
coordinates of transverse degree $j$ along the paths are $O(L^j)$.
The same bound holds for the inputs by the bounds on their controls.

We need a stronger estimate for the first primitives at the original
samples. For $a=x_i^2,F,F^2$ of transverse degree $j=2,2,4$,
respectively, we have
\begin{equation}\label{eq:vanish}
 \mathcopy{\sup_{0\le t\le T}|(Ia)(P^0(t))|\le C L^j\sqrt\zeta.}
\end{equation}
In fact $P^0(T)=\exp(TY)E_0$ by \eqref{eq:pullback}, with coefficients
of $E_0$ of transverse degree $j$ containing at least one $Y$ bounded
by $O(K^j\Delta)$ by homogeneity before enlargement. Each word of
$Ia$ starts with an $X$ and ends in $Y$. Hence the bound at $T$ is
$O(K^j\Delta)$. Join the original samples at $0,t,T$ by two paths.
For $a=x_i^2,F^2$ replacing $dy$ by ordinary time shows that the
integral of $a$ on this concatenation is $O(K^j\Delta)$. Positivity
bounds the integral on the first path alone. Apply Cauchy--Schwarz
there for $F$ and restore $dy$ to get \eqref{eq:vanish}.

\subsection{Primitives on the interval of changes}

Use the variable $\tau=(t-t_-)/H$ on $[t_-,t_+]$ and write
\begin{equation}\label{eq:lambda}
 \mathcopy{T_*=(t_+-t_-)/H=1+O(\mu),\qquad
 \omega=\zeta/H,\qquad W(\tau)=\frac{(T_*-\tau)^{s-5}}{(s-5)!}.}
\end{equation}
In this section arguments in $[0,T_*]$ refer to $\tau$, and $\J$
integrates from $\tau=0$. On any connector $dy_*/H$ differs from
$d\tau$ in total variation by $O(\omega)$. For $a$ as above and
$1\le b\le s-j$, set
\begin{equation}\label{eq:primitive}
 \mathcopy{M_b(a,p)=H^{-b}\left((I^ba)(p)-
 \sum_{i=1}^b (I^ia)(p_-)\frac{(y(p)-y(p_-))^{b-i}}{(b-i)!}\right),}
\end{equation}
where $p_-=P(0)=P^0(0)$ in the new variable. Put $M_0(a,p)=a(p)$.
The subtraction makes $M_b(a,p_-)=0$ and gives
$dM_b=M_{b-1}\,dy/H$ on connectors. Write $M_b(a)$ for its value
at $P(\tau)$ and $M_b^0(a)$ for the value at $P^0(\tau)$.
Their difference is just $H^{-b}$ times the difference of $I^ba$
since the sampled $y$'s agree exactly. On the input side use the
same definition with the common initial input in place of $p_-$.

For either output the primitives are $O(L^j)$ at samples and on
connectors. Indeed integrate first along a connector from $p_-$ to
the starting sample and then along the given connector. The total
variation of $y/H$ on these two paths is bounded. For $b\ge1$ the
oscillation of $M_b$ on a connector of duration $r$, or between
any two samples at most $r$ apart, is thus $O(L^j(r+\omega))$.
For $2\le b\le s-j$ this also gives
\begin{equation}\label{eq:quadrature}
 \mathcopy{M_b(a)=\J M_{b-1}(a)+O(L^j\omega)}
\end{equation}
and the same for $M_b^0$. To prove it, partition $[0,\tau]$ at
$\tau_i$ into pieces of length $\omega$ and a possible shorter
last piece. Set $a_i=M_{b-1}(a)(\tau_i)$ and
$\xi_i=(y(P(\tau_i))-t_-)/H-\tau_i=O(\omega)$. Integrating
along separate connectors gives
\[
 \mathcopy{M_b(a)(\tau)=\sum_i a_i(\tau_{i+1}-\tau_i)
           +\sum_i a_i(\xi_{i+1}-\xi_i)+O(L^j\omega).}
\]
Each piece costs $O(L^j\omega^2)$ in the approximation. The second
sum is $O(L^j\omega)$ by summation by parts, since
$\sum_i|a_{i+1}-a_i|=O(L^j)$. The first sum is the asserted
integral to the same accuracy.

For later use put $E=L^2H\lambda$. The scale conditions give
\begin{equation}\label{eq:budget}
 \mathcopy{\omega\lesssim L^3\lambda^s=o(\lambda^{s-2}),\qquad
 L^4\sqrt\omega+L^4\sqrt\zeta/H+L^2/n=o(E).}
\end{equation}
For example the two square-root terms divided by $E$ are bounded
by $C L^{13/2}\lambda^{s/2-1}=o(1)$ since $s\ge5$ and
$L^{12}\lambda\to0$. Thus \eqref{eq:vanish},
\eqref{eq:primitive} with $b=1$ and \eqref{eq:quadrature} give
$\mathcopy{\|M_b^0(a)\|_\infty=O(E)}$ for every admissible $b\ge1$.

\subsection{Two transverse letters along the word and four at the end}

We claim that
\begin{equation}\label{eq:moment}
 \mathcopy{|M_1(x_i^2)|+|M_1(F)-\J f|\le C L^2\lambda
 \qquad (0\le\tau\le T_*),}
\end{equation}
\begin{equation}\label{eq:second}
 \mathcopy{\left|M_{s-4}(F^2)(T_*)-
 \int_0^{T_*} W(\tau) f(\tau)^2\,d\tau\right|\le CE.}
\end{equation}
Here $f$ is the actual change of area in Lemma~\ref{lem:variation},
now expressed in the variable $\tau$.

At every sample \eqref{eq:relative} gives the hypothesis of
Lemma~\ref{lem:transfer} for $k=2$. For $a=x_i^2,F$, the words of
$I^{s-2}a$ have the required form. The change of the corresponding
input primitive is zero for $x_i^2$ and $\J^{s-2}f+O(\omega)$ for $F$.
Indeed the repeated integral with $b$ integrations uses the kernel
\[
 \mathcopy{\frac{1}{(b-1)!}\left(\frac{y(\tau)-y(u)}{H}\right)^{b-1}
 \qquad\text{against }dy(u)/H .}
\]
This follows by integrating \eqref{eq:area}, even when $y$ decreases.
The clock error is $O(\Delta/H)$ by \eqref{eq:clock} and the error in
replacing the last completed letter time by $\tau$ is $O(\mu)$.
Only the change $f=O(H)$ enters this integral, and insertions have
$dy=0$.

Set $b_x=M_1(x_i^2)-M_1^0(x_i^2)$ and
$b_F=M_1(F)-M_1^0(F)-\J f$. For either function $b$, apply
\eqref{eq:transfer} and then \eqref{eq:quadrature} $s-3$ times.
This gives
\[
 \mathcopy{\|\J^{s-3}b\|_\infty
 \le C\big(L H^{1/s}\eps^{1-2/s}+L^2\omega\big)
 \le C' L^2\lambda^{s-2}.}
\]
The original output must still be subtracted at this stage.
The oscillation of $b$ on an interval of length $r$ is at most
$C L^2(r+\omega)$. The difference of order $s-3$ of $\J^{s-3}b$
at step $\pm\lambda$, divided by the signed step to power $s-3$,
is an average of $b$ over shifts of size at most $(s-3)\lambda$.
Indeed each difference integrates over one step. Choose the sign
to stay in $[0,T_*]$. The average is $O(L^2\lambda)$ by the last
display and differs from the initial value by $O(L^2(\lambda+\omega))$.
Adding back the original primitive, of size $O(E)$, proves
\eqref{eq:moment}.

At $T_*$ the second part of \eqref{eq:relative} permits $k=4$.
Lemma~\ref{lem:transfer} applied to $I^{s-4}(F^2)$ gives an error
$O(L H^{1+2/s}\eps^{1-4/s})=O(E)$. We compute the change of the
input primitive as a polynomial in $v$ from Lemma~\ref{lem:variation}.
The area is $F^0+vf$ and the longitudinal coordinate is fixed. The
coefficient of $v^2$ is the repeated integral of $f^2$, which is
$\int_0^{T_*} W f^2\,d\tau+O(\omega)$ by the kernel formula. There
are no higher powers.

The coefficient of $v$ contains the mixed term $2F^0 f$. To bound
it, factor the terminal input as
\[
 \mathcopy{U_v(T_*)=U^0(T_*)D_{H,L}^{-1}\big(\bar R_v(T_*)\big).}
\]
In a word of $I^{s-4}(F^2)$ the differentiated suffix must contain
at least two transverse letters. The prefix therefore consists of
$l\le2$ transverse letters and contributes $O(L^l)$. Undoing
$D_{H,L}$ on the suffix contributes $L^{4-l} H^{s-4}$.
After division by $H^{s-4}$, \eqref{eq:firstvar} bounds the linear
term by $O(L^2/n)$. The subtracted initial terms in
\eqref{eq:primitive} do not depend on $v$. This proves
\eqref{eq:second} by \eqref{eq:budget} and the bound for the original
primitive.

\subsection{Local equality from one weighted integral}

Put $D_F=M_1(F^2)$, $Q_F=M_1(F)$ and
\[
 \mathcopy{D_0=D_F-\J(f^2),\qquad \psi=Q_F-\J f .}
\]
We prove
\begin{equation}\label{eq:local}
 \mathcopy{|D_0(\tau)|\le CE\qquad(0\le\tau\le 3/4).}
\end{equation}
For a connector on $I=[u,v]$ denote endpoint differences by
$\Delta_I$. By \eqref{eq:area} and \eqref{eq:connector},
\[
 \mathcopy{\int_I F_*\,d\tau=\Delta_I Q_F+O(L^2\omega),\qquad
 \int_I F_*^2\,d\tau=\Delta_I D_F+O(L^4\omega).}
\]
Let $\bar f_I$ be the average of $f$ on $I$. Integrating
$F_*^2\ge2\bar f_I F_*-\bar f_I^2$ gives
\[
 \mathcopy{\Delta_I D_0\ge 2\bar f_I\,\Delta_I\psi
        -\int_I |f-\bar f_I|^2\,d\tau-C L^4\omega .}
\]
Partition any $[u,v]$ into pieces $I$ of length $\sqrt\omega$ and
one possible shorter piece, using a separate connector on each.
The sequence of averages has variation at most $\Var f$, by
averaging the variation bound for one ordered sample per piece.
Summation by parts and \eqref{eq:moment} give
\[
 \mathcopy{\left|\sum_I\bar f_I\,\Delta_I\psi\right|
 \le(2\|f\|_\infty+\Var f)\|\psi\|_\infty
 \le C H L^2\lambda=CE .}
\]
Also $\sum_I\int_I|f-\bar f_I|^2\le\sqrt\omega\,(\Var f)^2$.
The remaining errors total $O(L^4\sqrt\omega)$. By \eqref{eq:budget},
\begin{equation}\label{eq:monotone}
 \mathcopy{D_0(v)\ge D_0(u)-CE\qquad(0\le u\le v\le T_*).}
\end{equation}
Taking endpoint differences before summation prevents the error
in $\psi$ from being multiplied by the number of pieces.

For $s=5$, \eqref{eq:second} gives $D_0(T_*)=O(E)$, which suffices
since $D_0(0)=0$. For $s>5$, apply \eqref{eq:quadrature} $s-5$
times in \eqref{eq:second} to obtain
\[
 \mathcopy{\left|\int_0^{T_*}(-W'(\tau))D_0(\tau)\,d\tau\right|\le CE .}
\]
The weight is nonnegative and its mass on $[u,T_*]$ is at least
$W(3/4)$ for $u\le3/4$, bounded below away from zero for fixed $s$.
By \eqref{eq:monotone}, $D_0\ge-CE$ everywhere and
$D_0\ge D_0(u)-CE$ on this tail. This proves \eqref{eq:local}.

It follows that on any $[u,v]\subset[0,3/4]$ a \emph{single}
connector across the interval satisfies
\begin{equation}\label{eq:four}
 \mathcopy{\begin{aligned}
 \int_u^v F_*^2\,d\tau&=\int_u^v f^2\,d\tau+O(E),&
 \int_u^v x_{i,*}^2\,d\tau&=O(L^2\lambda),\\
 \int_u^v F_*\,d\tau&=\int_u^v f\,d\tau+O(L^2\lambda),&
 \int_u^v \tau F_*\,d\tau&=\int_u^v \tau f\,d\tau+O(L^2\lambda).
 \end{aligned}}
\end{equation}
Only the last identity needs further explanation. By
\eqref{eq:moment} and \eqref{eq:quadrature},
$M_2(F)=\J^2 f+O(L^2\lambda)$. Subtract
$Q_F(u)(y(P(v))-y(P(u)))/H$ from its increment. On the connector
the result is the integral of $(y(P(v))-y_*)F_*/H$ against $dy_*/H$.
Replacing the clock by time gives the weight $v-\tau$ with error
$O(L^2\omega)$. The zeroth moment then gives the formula for the
first moment.

\section{The transverse length required by an area change}\label{sec:cost}

\begin{proof}[Proof of Theorem~\ref{th:free}]
Take the interval $\mathcopy{J'}$ of Lemma~\ref{lem:variation} and just one
connector between its endpoints. Its normalized times lie in
$[0,3/4]$ for large $n$, since $\mathcopy{J'}$ lies in the first half of $J$.
The affine function $a(t_-+H\tau)$ has both coefficients $O(H)$
by \eqref{eq:line} and the bound on $f$. Thus the errors in the two
linear moments of \eqref{eq:four} contribute only $O(HL^2\lambda)
=O(E)$ on expanding the square. Returning to the original time $t$
gives
\begin{equation}\label{eq:nearline}
 \mathcopy{\int_{J'}(F_*-a)^2\,dt
 \le C\ell\, |c|^2h^2+O(HE),\qquad
 \int_{J'}x_{1,*}^2\,dt\le CE .}
\end{equation}
Here $\mathcopy{\ell\asymp_s H}$ and $\mathcopy{h\asymp H^2/L^2}$ by \eqref{eq:mesh}.
In particular
\begin{equation}\label{eq:exponents}
 \mathcopy{\frac{E}{h^2}\lesssim \frac{L^6\lambda}{H^3}
 \lesssim L^{12}\lambda=(L/\Lambda)^{12}=o(1).}
\end{equation}
Consequently $HE=o(\ell h^2)$ and $E=o(\ell h)$.
The constant in the leading term of \eqref{eq:nearline} is
independent of $\theta$. For any fixed $\theta>0$ the other term
can be absorbed by taking $n$ large.

Divide $\mathcopy{J'}$ into equal intervals of length $b\in[Ah,2Ah]$, where
$A$ is a sufficiently large fixed constant. This is possible since
$\ell/h\to\infty$. In at least half of these intervals one may choose
a time in each of the first and last quarters with
\[
 \mathcopy{|F_*-a|\le |c|b/10,\qquad |x_{1,*}|\le\sqrt{|c|b}/10 .}
\]
Indeed by \eqref{eq:nearline} the measure violating the first bound
is $O(\ell/A^2)+o(\ell)$ and that violating the second is
$O(E/(|c|b))=o(\ell)$. If a quarter fails, it contributes its full
length to the bad set.

Between the chosen times the area differs by at least $3|c|b/10$
in absolute value. If $V$ is the transverse variation in that
interval, horizontality gives $dF_*=x_{1,*}\,dx_{2,*}$ and hence
\[
 \mathcopy{3|c|b/10\le \big(\sqrt{|c|b}/10+V\big)V .}
\]
Thus $V\gtrsim\sqrt{|c|b}$. Summing over the good intervals yields
\begin{equation}\label{eq:cost}
 \mathcopy{\Var_{J'}x_*\gtrsim_s\sqrt{|c|}\,\frac{H}{\sqrt h}
        =\sqrt{|c|NH}\ \gtrsim_s\sqrt{|c|}\,L .}
\end{equation}
In case (ii) the slope has magnitude $B$, so choose $\theta$ small
enough that the term $C_1\sqrt\theta\,L$ of \eqref{eq:connector}
is less than half this lower bound. With that $\theta$ fixed, the
lower bound in case (i) is still a positive constant times $L$,
and there is no insertion term of order $L$ in its upper bound.
Both cases contradict $K=o(L)$, proving \eqref{eq:free}.
\end{proof}

\begin{remark}
The same obstruction holds in every fixed rank $r\ge3$. Use a free
basis $Y,X_1,\ldots,X_{r-1}$ and the same extra letter. Enlarge
all $r-1$ transverse coordinates and count all of them in $\nu$.
The bound on the variation in \eqref{eq:connector} holds for the
full transverse vector. In Lemma~\ref{lem:variation} use
$1+\sum_{j=0}^s r^j$ locations to cancel the first variation,
including words containing the new letters. The identities for
$x_1,x_2,F$ and the lower bound \eqref{eq:cost} use only the
first two transverse directions. Thus \eqref{eq:free} holds on the larger group with a constant
depending on $s$ and $r$.
\end{remark}

\section{Comparing two metrics on the same group}\label{sec:aggregate}

We prove \eqref{eq:comparison}. Unlike the comparison with the cone,
all products now take place in \emph{one} group. This permits a
correction to be made at the position where it was generated.
The distinction is important even for the integer rounding of real
words. Bodart \cite[Lemma 2.4 and Remark 2.5]{Bodart} studies the
cost of restricting the number of constant-letter pieces. We allow
arbitrary numbers of pieces and control the cost of correcting their
product. The counterexample in \cite[Corollary 4.5]{Bodart} concerns
a bounded error for the Stoll metric, a different question from
the square-root estimates here. The two metrics we compare may
assign different lifts to a projected vector.

\subsection{Bounded pieces and their errors}

Use the filtration of Section~\ref{sec:upper}, with arbitrary
complements in the absence of a lattice, and put $G_i=\exp\g_i$.
Every continuous metric under consideration gives the manifold
topology. Its unit ball is bounded in logarithmic coordinates, as follows
by integrating the bounded controls successively in each layer.
For any of the continuous metrics a group element with
$|(\log g)_i|\le C R^i$ for $R\ge1$ costs $O(R)$. In the proof
of \eqref{eq:box}, take a finite list of admissible vectors spanning
the abelianization and use real parameters for their iterated
commutators. A real coefficient of size $O(R^i)$ is a product of $i$
real numbers of size $O(R)$, and there is no lattice remainder.
The bound on each higher layer follows by scaling the product of a
bounded number of factors. For a lattice and $v\in G_i$ satisfying
the same bounds we can write
\begin{equation}\label{eq:round}
 \mathcopy{v=b u,\qquad b\in\Gamma_i,\qquad
 u\ \text{in a fixed compact subset of }G_i,\qquad |b|_S=O(R).}
\end{equation}
Use a compact set of representatives for $\Gamma_i\backslash G_i$,
then apply \eqref{eq:box} to $v u^{-1}$.

Fix $g$ in the common domain with $d_1(1,g)\le n$. Take a path
to $g$ of cost at most $d_1(1,g)+1$ and split it into $O(n)$
pieces of cost at most one, or split a shortest word into letters. Denote their increments by
$v_i$. The projected norm of each $\pi v_i$ is at most its cost.
For a continuous $d_2$, choose an exponential $u_i$ realizing the
same projection at no greater cost. Then $v_i=u_i w_i$ with
$w_i\in G_2$ bounded. For a word metric $d_2$, express each projection
as a nonnegative combination of projected letters with total
coefficient at most the cost. Round the cumulative coefficients down
as in Section~\ref{sec:upper} and let $u_i$ be the resulting bounded
words. Append to the last $u_i$ a bounded word to match the final
horizontal projection exactly. This is possible since the total discrepancy
belongs to a bounded part of the projected lattice. If $\xi_i\in V_1$
is the horizontal discrepancy after the $i$th piece, then
\[
 \mathcopy{\exp(\xi_{i-1})v_i\exp(-\xi_i)=u_i w_i,\qquad w_i\in G_2 ,}
\]
with $\xi_0=\xi_{\rm end}=0$. All factors are bounded and this
formula telescopes. The accepted pieces $u_i$ cost at most the
original cost plus $O(1)$. It remains to realize the interspersed
errors $w_i$.

\subsection{Concentration of corrections in one block}

Use coordinates scaled by $\delta_{1/R}$ in this paragraph. Their
bracket and all product polynomials have bounded coefficients,
uniformly for $R\ge1$. A list of logarithms with bounded sum of
norms has all partial products bounded, uniformly in the length of
the list. Indeed in each layer the increment is bounded by the norm
of the new logarithm times a fixed polynomial of the lower layers
and of that logarithm. Induction proves the assertion.

\begin{lemma}[Preserving the first variation]\label{lem:compress}
In such a list allow interspersed additional logarithms $v_i\in V_d$
with $\sum |v_i|\le a\le1$. They can be replaced by a bounded number
of logarithms in $V_d$, at original positions, with total norm
$\le a$, together with a logarithm in $V_{2d}$ of size $O(a^2)$
at the start. The remaining left error has log in $\g_{2d+1}$
of size $O(a^2)$. Layers above the class are interpreted as zero.
\end{lemma}

\begin{proof}
Remove the additional logarithms to form a base product $p$,
retaining \emph{all} other factors. If $p_i$ is the prefix in this
base product at the removed position, the original product is
\[
 \mathcopy{\left(\prod_i\exp(\Ad(p_i)v_i)\right)p}
\]
in the scaled law. These adjoint maps preserve the filtration
and have uniformly bounded norms. Omit the zero vectors and let
$m=\sum_i|v_i|$. If $m=0$ there is nothing to replace. Otherwise
apply Carath\'eodory's theorem to the points $\Ad(p_i)v_i/|v_i|$
with weights $|v_i|/m$. After multiplication by $m$, at most
$\dim G+1$ terms suffice to preserve the sum of the transported
vectors. Insert the reweighted vectors before transport
at their original positions, in their original order.

The logarithm of the product of the transported factors differs
from their sum by $O(a^2)$ in $\g_{2d}$. Indeed for small total
norm the successive logarithms are $O(a)$ by the product bound
with the layer induction, and the nonadditive increment for a new
vector $w$ is $O(a|w|)$. For $a$ bounded away from zero the compact
bound suffices. All nonlinear terms contain at least two factors
in $\g_d$. Thus the quotient of the original product by the new
one on the right has log in $\g_{2d}$ of size $O(a^2)$.
Prepend the exponential of its $V_{2d}$ component to the new product.
The remaining left error has the asserted properties by the product
formula.
\end{proof}

\subsection{The scale for each degree}

The chain definition \eqref{eq:chain} is equivalent to
\begin{equation}\label{eq:rec}
 \mathcopy{E_d=\max\left(\{2\}\cup
 \left\{E_p+\frac{d-2p}{d-1}:2\le p,\ 2p<d\right\}\right).}
\end{equation}
Indeed one may increase the last entry of any nonempty chain to
$d$ without decreasing its value. Conversely, if a maximizing
chain for $E_p$ stops at $\mathcopy{p'\le p}$, appending $d$ gains
$\mathcopy{(d-2p')/(d-1)\ge(d-2p)/(d-1)}$. Thus \eqref{eq:rec} holds even
when the best chain for $E_p$ does not end at $p$. Clearly $E_d$
is nondecreasing. Define
\[
 \mathcopy{\alpha=n^{-1/E_s},\qquad R_d=\alpha^{-E_d},\qquad
 M_d=n/R_d\ge1 .}
\]
We shall spend $O(n\alpha)$ at each of the finitely many degrees.
Keep an exact product of accepted bounded pieces and pending factors.
Initially the latter are the bounded errors above. At entry to stage
$d$, all pending logarithms are in $\g_d$. The following types are
allowed, with constants independent of $n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The initial type has $|e_j|\le C a$ for each component of a
pending logarithm $e$, with $0<a\le1$ and $\sum a\le C n$.
\item Errors created at a previous stage $p$ belong to $\g_{2p+1}$
and satisfy
\begin{equation}\label{eq:pending}
 \mathcopy{|e_j|\le C a\alpha^{2p} R_p^j,\qquad
 0<a\le1,\qquad \sum a\le C M_p .}
\end{equation}
\end{enumerate}
The sums are over each type. A factor may be cut proportionally
along its exponential, splitting $a$ accordingly. Extract the degree
$d$ component as a separate exponential at its position, followed by
a residual in $G_{d+1}$. The residual obeys the same bounds, since
after scaling by $R_p$ every term of its logarithm contains a factor
$O(a\alpha^{2p})$. The argument for the initial type uses scale one.

The sum of the norms of degree $d$ components is
$O(M_d\alpha^d R_d^d)$. For the initial type this follows from
$E_d(d-1)\ge d$. For type $p$ only $2p<d$ contributes, and
\[
 \mathcopy{M_p\alpha^{2p}R_p^d
  = n\alpha^{2p-E_p(d-1)}
  \le n\alpha^{d-E_d(d-1)}
  = M_d\alpha^d R_d^d}
\]
by \eqref{eq:rec}. For each $j>d$ the sum of norms is
$O(M_d R_d^j)$ since $R_p\le R_d$.

Assign mass $1/R_d$ to each accepted bounded piece, mass
$|e_d|/(\alpha R_d)^d$ to each extracted component and mass
$\sum_{j>d}|e_j|/R_d^j$ to each residual. The total is $O(M_d)$.
Divide in order into $O(M_d)$ blocks of mass at most two, splitting
pending exponentials when necessary and keeping accepted letters
whole. Splitting a residual does not increase the sum of its
parameters $a$. In each block scaled by $R_d$, the base list of
Lemma~\ref{lem:compress} has bounded total log norm and the additional
norm is at most $2\alpha^d$. We may take $n$ large. The lemma leaves
one new pending error of type $d$ per block, satisfying
\eqref{eq:pending} with $a=1$ and $p=d$. The new factors to be
accepted, in degrees $d$ and $2d$, have unscaled sizes bounded by
$C(\alpha R_d)^d$ and $C(\alpha R_d)^{2d}$, respectively.

For continuous $d_2$ realize each such factor in length
$O(\alpha R_d)$, since $\alpha R_d\ge1$. Cut the realization into
pieces of length at most one for future stages. This adds
$O(M_d\alpha R_d)=O(n\alpha)$ pieces and length. For word metrics
use \eqref{eq:round} at scale $\alpha R_d$ instead. The accepted
cost is the same, with $O(M_d)$ bounded remainders in $G_d$,
which we now handle.

\subsection{Carrying only degree \texorpdfstring{$d$}{d} through the lattice}

Scan the resulting product from the left, retaining a single bounded
carry $\exp\xi$ with $\xi\in V_d$, initially zero. The following
identities are in unscaled coordinates.
\begin{enumerate}[label=\textup{(\roman*)}]
\item To cross an accepted letter $x$, write
$\exp\xi\,x=xu\exp\xi$, where
$u=x^{-1}\exp\xi\,x\exp(-\xi)$ is bounded in $G_{d+1}$. Leave $u$
as an initial-type error at this position.
\item To cross an existing higher error $\exp e$, leave
$\exp(\Ad(\exp\xi)e)$ in its place. This bounded conjugation preserves
\eqref{eq:pending} up to a constant, since it never lowers degree
and $R_p\ge1$.
\item At a new bounded remainder $w\in G_d$, reduce
$\xi+(\log w)_d$ to a bounded fundamental domain of the projected
lattice, obtaining $\mathcopy{\xi'}$. Choose $\mathcopy{x'\in\Gamma_d}$ from a fixed
finite set lifting the subtracted vector. Write
$\mathcopy{\exp\xi\,w=x'u'\exp\xi'}$, where $\mathcopy{u'}$ is bounded in $G_{d+1}$.
Accept a bounded word for $\mathcopy{x'}$ and leave $\mathcopy{u'}$ behind.
\end{enumerate}
A bounded remainder is treated by (iii) immediately after its
accepted word, so a newly accepted correction never has to cross
an earlier factor. In (i) an accepted word is read one letter at a
time. At the end the remaining carry projects to a lattice vector.
Indeed modulo $G_{d+1}$ all pending errors have disappeared, and
the target and the accepted product are lattice elements. One last
operation of type (iii), with $w=1$, thus allows carry zero. The scan leaves
$O(n)$ bounded errors in addition to the higher types, with only
$O(M_d)$ new bounded words from (iii). Each existing higher factor
is crossed once in this stage. The number of accepted pieces stays
$O(n)$ since there are only $s-1$ stages. In particular no rounding
remainder of higher degree was moved across a long suffix.

After stage $s$ the product is exact. Summing the costs gives
$d_2(1,g)\le d_1(1,g)+O(n^{1-1/E_s})$ for $d_1(1,g)\le n$.
This bounds $d_2(1,g)$ by $O(n)$ so that the reverse estimate can
be applied with a constant multiple of $n$. This proves
\eqref{eq:comparison}.

\begin{corollary}[Graded completions]\label{cor:graded}
If the torsion-free quotient of $\Gamma$ has a Mal'cev completion
admitting a Carnot grading, then for $s\ge2$
\begin{equation}\label{eq:carnot}
 \mathcopy{L_n(\Gamma,S)=O(n^{-1/E_s}).}
\end{equation}
\end{corollary}

\begin{proof}
Pass to the torsion-free quotient as in Section~\ref{sec:upper}.
Identify its completion with the graded group by the grading. Apply
\eqref{eq:comparison} to the word metric and the limiting horizontal
metric, also on differences of points. A compact fundamental domain
makes the lattice $O(1)$-dense in the latter metric. Given a point
in its radius-$n$ ball, approximate by a lattice point, then
truncate a shortest word at $n$ letters. By \eqref{eq:comparison}
the deleted suffix has length $O(n^{1-1/E_s})$, and each letter
has bounded continuous cost. In the other direction cut continuous
minimizers at radius $n$ as in Section~\ref{sec:upper}. Rescale by
the grading.
\end{proof}

Thus the square-root estimate holds through class four for Carnot
completions, while the unrestricted estimate already fails in class
three. Theorem~\ref{th:free} shows that class five is exactly the
first possible failure among groups with Carnot completion.

\section{Sharp examples at fixed points}\label{sec:chain}

\subsection{Changing the lift of one generator}

In the free nilpotent group of Section~\ref{sec:free} take the two
continuous metrics with $\ell^1$ unit balls in the frames
\[
 \mathcopy{(Y,X_1,X_2),\qquad (Y+BZ,X_1,X_2).}
\]
The substitution $Y\mapsto Y+BZ$ fixing the $X_i$ is an automorphism
by freeness, with inverse given by changing the sign of $B$.
For the word metrics take $S_0$ and replace the pair
$\exp(\pm Y)$ by $\exp(\pm(Y+BZ))$. The new set generates the
same lattice. It generates modulo the commutator subgroup by the
free abelianization. The iterated commutators of its letters then
generate every lower central quotient, since their values there
depend only on abelianized inputs. Successively correcting through
these quotients proves generation. In fact the substitution restricts
to an automorphism of the lattice as well.

The first distance to $\exp(nY)$ is exactly $n$ by horizontal
projection. Scale any path for the second distance by $\delta_{1/n}$
and parametrize by its original length divided by $n$.
A word is treated as a concatenation of its exponential arcs.
The scaled duration is $T=1+e$, where $e$ denotes the relative excess length,
and the left logarithmic velocity is
\[
 \mathcopy{\dot y(Y+\rho_0 Z)+\dot x_1 X_1+\dot x_2X_2,\qquad
 \rho_0=B/n,\qquad |\dot y|+|\dot x_1|+|\dot x_2|\le1 .}
\]
We have $y(T)=1$, $x(T)=0$ and $\int_0^T(1-\dot y)\,dt=e$.
It suffices to consider $e$ small. Use the entire matrix
$F=([X_iX_j])_{1\le i,j\le2}$ in this section, with Frobenius norm.
By multiplication and the shuffle identity,
\begin{equation}\label{eq:matrix}
 \mathcopy{F=\int_0^t x\,dx^{\mathsf T}+\rho_0 J_0 y,\qquad
 F+F^{\mathsf T}=xx^{\mathsf T},\qquad
 J_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.}
\end{equation}
Since $F(T)=0$ and $\Var x\le e$, we get
$\rho_0\lesssim e^2$ and $\mathcopy{\|F\|_\infty\lesssim e^2}$. This proves
the lower bound for the chain of length zero.

\subsection{Why degree five changes the exponent}\label{subsec:five}

For $s\ge5$ we also have
\begin{equation}\label{eq:fifth}
 \mathcopy{\int_0^T |F|^2\,dy=0,\qquad
 \int_0^T |F|^2\,dt\lesssim e^5.}
\end{equation}
The first integral is the value of $I(|F|^2)$ at $\exp Y$.
Every word in this coordinate contains an $X$. The second estimate
follows from $\int(1-\dot y)\,dt=e$.

Split $[0,T]$ into $\mathcopy{\lceil A e^2/\rho_0\rceil}$ equal intervals of
length $h$. Except for a fraction at most $1/D$, they satisfy
\begin{equation}\label{eq:good}
 \mathcopy{r=\int_I(1-\dot y)\,dt\le D e h ,}
\end{equation}
where $D>1$ is fixed. For $I=[u,u+h]$ of this kind choose a unit
vector $v\perp x(u)$ and put $w=J_0^{\mathsf T}v$. For $p=v^{\mathsf T}Fw$
we have
\begin{equation}\label{eq:orth}
 \mathcopy{|p(t)-p(u)-\rho_0(y(t)-y(u))|\le(\Var_I x)^2\le D^2 e^2h^2 .}
\end{equation}
The orthogonal projection removes any dependence on the size of
$x(u)$. Since $h\le 2\rho_0/(A e^2)$ and
$|y(t)-y(u)-(t-u)|\le r$, take $A$ sufficiently large after $D$ and
then $e$ small. The error from an affine function of slope $\rho_0$
is at most $\rho_0 h/20$. An affine function with this slope has squared integral at least
$\rho_0^2 h^3/12$ for every intercept. The triangle inequality in
$L^2(I)$ gives
$\int_I|F|^2\,dt\gtrsim \rho_0^2 h^3$. Summing gives
\begin{equation}\label{eq:five}
 \mathcopy{e^5\gtrsim \rho_0^2 h^2\asymp \rho_0^4/e^4,\qquad
 e\gtrsim \rho_0^{4/9}.}
\end{equation}
The excess in original units is at least of order $\mathcopy{n^{5/9}}$.
We next give the iteration that recovers all odd chains.

\subsection{Iterating the square integral}

Fix a chain as in \eqref{eq:chain}, with $l\ge1$ and $q_i$ odd
for $i\ge1$. Put $q_1=5+2a$, $I_y f(t)=\int_0^t f\,dy$, and
\begin{equation}\label{eq:steps}
 \mathcopy{U_1=I_y^a F,\qquad U_{i+1}=I_y^{b_i}(|U_i|^2),\qquad
 b_i=(q_{i+1}-2q_i+1)/2 .}
\end{equation}
Start at $F$ of degree two. Each integration raises the degree by
one, and taking a squared norm doubles it. Thus $U_i$ has degree
$(q_i-1)/2$. Each successive function $V$ in the construction,
including intermediate primitives, satisfies $\int |V|^2\,dy=0$,
since its squared norm followed by $I$ has degree at most $s$ and
vanishes at the target. Here we count a square followed by its
first integral as a single step.

If $V$ has degree $d$, then
$\mathcopy{\|V\|_\infty\lesssim e^d}$ and $\int |V|^2\,dt\lesssim e^{2d+1}$.
For the initial matrix this is \eqref{eq:fifth}. For each subsequent
step the derivative is bounded by $C e^{d-1}$ by induction. If
$\mathcopy{M=\|V\|_\infty}$ and the Lipschitz bound is $L_0>0$, integrate
backward from a maximum over length $M/L_0$, possible since $V(0)=0$.
This gives $M^3/(3L_0)\le\int |V|^2dt\le eM^2$ and proves the claim.
In particular
\begin{equation}\label{eq:energy}
 \mathcopy{\int_0^T |U_i|^2\,dt\lesssim e^{q_i}.}
\end{equation}

\subsection{Local control of backtracking}

Fix a smooth function $\phi$ supported in $(1/8,7/8)$ with
$0\le\phi\le1$, symmetric about $1/2$, nondecreasing up to $1/2$
and equal to one on $[1/3,2/3]$.

\begin{lemma}\label{lem:absorb}
Let $V$ be any function of degree $d$ in the preceding iteration
starting with $F$. On $I=[u,u+h]$ put $z=(y-y(u))/h$,
$r=\int_I(1-\dot y)\,dt$. If $r/h$ is sufficiently small and
$\rho_0\le r$, then
\begin{equation}\label{eq:absorb}
 \mathcopy{\int_I |V|^2\phi(z)\,dy
 \ge \tfrac12\int_I |V|^2\phi(z)\,dt-Cr^{2d+1}.}
\end{equation}
More generally, $r$ on the right and in the hypotheses may be
replaced by any positive upper bound for the clock loss.
\end{lemma}

\begin{proof}
Use $r$ for the chosen upper bound. List the functions through
$V$ as $V_0=F,\ldots,V_j=V$, of degrees $d_i$. Each step integrates
the preceding function or its squared norm against $dy$. Let
$\theta_0=1$, and retain $\theta_i$ on integration alone or double
it for a squared norm followed by integration.

For a large fixed $M_0$, let $H=M_0 r$. At any time $t$ with
$\phi(z(t))>0$, move a time $H$ forward if $z(t)\le1/2$ and
backward otherwise. This stays inside $I$ for $H/h$ small, since
$|z(t)-(t-u)/h|\le r/h$. On the second half of this short interval
the weight is at least its initial value. Indeed the change toward
the center in the $y$ coordinate is between $H/2-r$ and $H$,
and a crossing of $1/2$ stays in the plateau.
Set
\[
 \mathcopy{A=\max_{0\le i\le j}
       \left(\frac{|V_i(t)|}{H^{d_i}}\right)^{1/\theta_i}.}
\]
If $A$ is bounded then $|V(t)|^2\lesssim H^{2d}$. For large $A$
normalize time on this interval in the chosen direction to
$0\le\tau\le1$ and set $g_i=V_i/(H^{d_i} A^{\theta_i})$.
Initially their norms have maximum one. The supremum of $|g_0(\tau)-g_0(0)|$ is at most
\[
 \mathcopy{C\left(A^{-1/2}+A^{-1}+\frac{\rho_0}{HA}\right),}
\]
because $|x(t)|^2\le2|F(t)|$ by \eqref{eq:matrix}, $x$ moves by
at most $H$, and $y$ by at most $H$. The normalized derivative of
the clock differs in $L^1$ from a fixed sign by at most $1/M_0$.

For all sufficiently large $A,M_0$ there is a uniform lower bound
$\int_{1/2}^1|g_j|^2\,d\tau\ge c>0$. Otherwise take a sequence
with $A,M_0\to\infty$, convergent initial data and fixed direction.
By the integral recursions the functions converge uniformly to
polynomials starting with a constant and with derivatives given by
the preceding polynomial or its squared norm, up to the common sign.
The last polynomial would vanish identically. Differentiating back
through the list forces all initial data to vanish, a contradiction.
The argument uses $\rho_0/H\le1$.

Combining the two bounds on $A$ gives
\[
 \mathcopy{|V(t)|^2\phi(z(t))\le
 \frac{C}{M_0r}\int_I |V|^2\phi(z)\,dt+C_{M_0}r^{2d}.}
\]
The first constant is independent of large $M_0$. Integrate against
$(1-\dot y)dt$ and fix $M_0$ sufficiently large to absorb half the
integral. Finally require $r/h$ sufficiently small for this $M_0$.
\end{proof}

\subsection{Passing between scales}

Let $c_0=2$ and $c_{i+1}=c_i+(q_{i+1}-2q_i)/(q_{i+1}-1)$, and put
\[
 \mathcopy{P_i=\rho_0^{-1}e^{c_i},\qquad B_i=e^{q_i}P_i^{-(q_i-1)}\quad(i\ge1),}
\]
where $P_0=\rho_0^{-1}e^2$. Direct substitution gives
\begin{equation}\label{eq:balance}
 \mathcopy{B_1=\rho_0^2 P_0^{-2a-2},\qquad
 B_{i+1}=B_i^2P_i^{-2b_i}.}
\end{equation}
We show $P_i\gtrsim1$ successively. We already know this for $i=0$.
It is enough to work as $e\to0$, since otherwise the desired lower
bound is immediate for large $n$.

Once $P_i\gtrsim1$, choose a sufficiently large fixed $A_i$ and
split the duration into $\mathcopy{\lceil A_i P_i\rceil}$ equal intervals of
length $\mathcopy{h_i\asymp1/P_i}$. Require \eqref{eq:good} with a fixed $D_i$
on this partition, allowing an arbitrarily small fixed exceptional
fraction by increasing $D_i$ before choosing $A_i$.

Start as in Section~\ref{subsec:five}. On each good interval of
length $h_0$, use $p$ in \eqref{eq:orth} and integrate $\mathcopy{p\phi'(z)}$
against $dy$. The constant term vanishes, and the linear term in
$y-y(u)$ gives $-\rho_0 h_0^2\int_0^1\phi$. This substitution
uses a primitive, so it is valid even with backtracking. The
endpoint in $z$ is beyond the support. The error is
$O(D_0^2 e^2 h_0^3)$ and is absorbed by increasing $A_0$.
In detail, integration by parts gives
\[
 \mathcopy{\int_I p\phi'(z)\,dy
 =(-1)^a h_0^{-a}\int_I v^{\mathsf T}U_1 w\,\phi^{(a+1)}(z)\,dy .}
\]
There are no boundary terms, since the endpoint values of $z$ are
outside the support. The vectors $v,w$ are fixed on $I$.
Cauchy--Schwarz and \eqref{eq:balance} now give
\[
 \mathcopy{\int_I |U_1|^2\,dt\gtrsim h_0\rho_0^2 h_0^{2a+2}
     \gtrsim h_0 B_1 .}
\]
Summing and applying \eqref{eq:energy} yields $P_1\gtrsim1$.

Suppose that on all but a small fraction of intervals of length
$h_{i-1}$ we have $\int_I |U_i|^2dt\ge c h_{i-1}B_i$, and that
$P_i\gtrsim1$. If $i<l$, construct the next partition.
Since $c_i>c_{i-1}$, the ratio $h_{i-1}/h_i$ tends to zero.
On a good interval $I$ of length $h_i$ the central time segment
of length $h_i/10$ lies in the plateau of $\phi(z)$. Except for
a fraction at most twenty times the preceding exceptional fraction,
at most half that segment is covered by previously bad intervals.
Two partial intervals cost at most $2h_{i-1}$. Consequently
\[
 \mathcopy{\int_I |U_i|^2\phi(z)\,dt\gtrsim h_i B_i}
\]
with a constant independent of $A_i$ once $e$ is sufficiently small.
The exceptional fractions can be fixed in advance. For example,
require at most $1/4$ at the last stage and, going backwards,
allow a fortieth of the next tolerance at each preceding stage.
Choose each $1/D_i$ within half of its tolerance.

Apply Lemma~\ref{lem:absorb} with the upper bound $r=D_i e h_i$.
Here $\rho_0/(e h_i)=O_{A_i}(e^{c_i-1})\to0$. The ratio of its
error to $h_i B_i$ is bounded by a constant times
\[
 \mathcopy{D_i^{q_i}(h_i P_i)^{q_i-1}\le
 D_i^{q_i}(2/A_i)^{q_i-1}.}
\]
Thus we can ensure $\int_I |U_i|^2\phi(z)\,dy\gtrsim h_i B_i$.
Integrate by parts $b_i$ times. The exact identity
\[
 \mathcopy{\int_I |U_i|^2\phi(z)\,dy
 =(-1)^{b_i}h_i^{-b_i}\int_I U_{i+1}\phi^{(b_i)}(z)\,dy}
\]
and $|\dot y|\le1$ give by Cauchy--Schwarz
\[
 \mathcopy{\int_I |U_{i+1}|^2\,dt\gtrsim h_i^{2b_i+1}B_i^2
      \gtrsim h_i B_{i+1}.}
\]
Summing and using \eqref{eq:energy} proves $P_{i+1}\gtrsim1$.
This completes the induction. At the last stage
$e\gtrsim \rho_0^{1/c_l}$. Maximizing over the odd chains proves
\eqref{eq:fixedlow}.

\subsection{Large class and individual powers}

The two sides of Theorem~\ref{th:fixed} give
$E_s^\circ\le1/\gamma_s\le E_s$. For a step of a chain with ratio
$R=q_{i+1}/q_i>2$, the summand of \eqref{eq:chain} is
$1-2/R+O(1/q_{i+1})$. The sum of the errors is bounded uniformly
by geometric growth. The maximum of $(1-2/R)/\log R$ for $R>2$
is $2/R_*$, by differentiation. Indeed $R-2(1+\log R)$ is strictly
increasing there and changes sign. Summing the logarithms proves
the upper half of \eqref{eq:asymp}. For the lower half take the
nearest odd integer to $R_*q_i$ at each step, stopping before
exceeding $s$. The ratios differ from $R_*$ by $O(1/q_i)$,
a summable error, and the last entry is comparable to $s$.
This proves \eqref{eq:asymp}. No uniformity in the class is
required of the metric comparison constants.

\begin{table}[ht]
\centering
\caption{Additive powers in the fixed-point comparison. Matching
entries give the optimal power.}\label{tab:powers}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Class $s$ & $2$--$4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $25$\\
\midrule
Lower $1-1/E_s^\circ$ & $1/2$ & $5/9$ & $5/9$ & $3/5$ & $3/5$ & $13/21$ & $47/71$\\
Upper $1-1/E_s$ & $1/2$ & $5/9$ & $7/12$ & $3/5$ & $11/18$ & $13/21$ & $47/71$\\
\bottomrule
\end{tabular}
\end{table}

For example, in class $25$ the chain $(2,7,25)$ has value
$2+1/2+11/24=71/24$. The direct step $(2,25)$ gives only $23/8$.
For the upper bound one may maximize over the intermediate index
$5\le p\le12$. On this range $E_p=2+(p-4)/(p-1)$ by
\eqref{eq:rec}, and the maximum of
$E_p+(25-2p)/24$ occurs at $p=7$. The first nontrivial iteration
thus has a visible effect even at finite class.

\section{Consequences and remaining questions}\label{sec:end}

There are three different conclusions. Over all nilpotent groups,
the short commutator in \eqref{eq:comm} realizes the worst universal
power $1/s$. When the completion admits a Carnot grading,
Corollary~\ref{cor:graded} improves the upper estimate. In that class
the first failure of the square-root bound occurs at five, since the
two lifts of a single direction in \eqref{eq:two} force a positive
extra cost for any correspondence. Finally, with the identity
matching imposed, the larger discrepancy in \eqref{eq:fixedlow}
is possible even for isometric metrics.

To put these conclusions on a common scale, let $\beta_s$ be the
supremum of the exponents $\beta$ such that $\mathcopy{L_n=O(n^{-\beta})}$
for every marked lattice of class at most $s$ with Carnot completion.
Recall that $\gamma_s$ measures the error in the prescribed
comparison after division by $n$. Then
\begin{equation}\label{eq:three}
 \mathcopy{\begin{aligned}
 \beta_s=\gamma_s&=1/2 &&(2\le s\le4),\\
 1/E_s\le\beta_s&\le 59/120 &&(s\ge5),\\
 1/E_s\le\gamma_s&\le 1/E_s^\circ &&(s\ge5).
 \end{aligned}}
\end{equation}
The first equality uses the class-two example of
Section~\ref{sec:sharp} for the upper bound on $\beta_s$. The
upper bound on $\gamma_s$ follows from the pair of metrics in
Section~\ref{sec:chain}. For the bound on $\beta_s$ one can use the class-five example
of Theorem~\ref{th:free} for every $s\ge5$, since the class is
bounded above by $s$. The other bounds follow from
Theorem~\ref{th:fixed} and Corollary~\ref{cor:graded}.

For example, in class five the worst power over all groups is
$1/5$. The normalized fixed-point error has sharp power $4/9$.
For Carnot completions the best Gromov--Hausdorff power is still
undetermined, with
\[
 \mathcopy{4/9\le\beta_5\le 59/120 .}
\]
The lower endpoint comes from a particular matching. To raise it
one would need to exploit the freedom of a correspondence, as is
already possible for the isometric pairs of Section~\ref{sec:chain}.
To lower the upper endpoint one would need a stronger obstruction
valid for every matching.

A separate question is whether the restriction to odd entries
after the first in \eqref{eq:chain} is necessary for sharp
fixed-point examples. The first gap occurs in class six.
The upper estimate permits the step $(2,6)$. In the lower estimate
the observable $I(|V|^2)$ always has odd degree. Adding one more
integration would give a weighted square, whereas the iteration in
Section~\ref{sec:chain} uses the same unweighted energy estimate
on the entire path at every stage.

\subsection*{Calculation files}

The accompanying Python programs use rational arithmetic.
\texttt{central.py} evaluates the commutator in \eqref{eq:comm}
by matrix multiplication. \texttt{magnus.py} checks the integral
substitutions of Lemma~\ref{lem:integer} through class nine.
\texttt{area.py} expands products in the
truncated tensor algebra. In classes five through eight it compensates
a constant change of area rate by impulses at $s-1$ interior points.
It checks the derivative in every coordinate and compares the
weighted square in \eqref{eq:second} with a separate polynomial
integration. In classes five through seven, \texttt{interval.py}
compresses the discrete moments of an area change, rounds the
insertions and computes the resulting nonzero mixed term. It checks
\eqref{eq:primitive} for the squared area by direct integration on
a path with backward motion. \texttt{scales.py} checks
the scale inequalities, the sum of endpoint errors in
\eqref{eq:monotone} and the two choices of letters in
Lemma~\ref{lem:two}. \texttt{chains.py} computes
Table~\ref{tab:powers} by enumeration and by the recurrence, and
checks \eqref{eq:balance}. Run \texttt{python verify.py} with Python
3.9 or later in the directory containing the programs. Only the
standard library is needed. The proofs above are independent
of these finite calculations.

\clearpage
\phantomsection

\end{document}